\documentclass{amsart}
\usepackage[a4paper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newtheorem*{statement4}{Theorem A}
\newtheorem*{statement5}{Theorem B}
\newtheorem*{statement6}{Theorem C}
\newtheorem*{statement11}{Corollary D}
\newtheorem*{statement27}{Lemma 2.1}
\newtheorem*{statement85}{Proposition 5.1}
\newtheorem*{statement99}{Proposition 5.2}
\newtheorem*{statement110}{Proposition 6.1}
\newtheorem*{statement116}{Corollary 6.2}
\newtheorem*{statement128}{Lemma 7.1}
\newtheorem*{statement153}{Theorem 8.1}
\newtheorem*{strata}{Proposition 3.1}
\title[Cubic branch descent]{Cubic Branch Descent and Sums of Twisted Cubics}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{24 December 2026\quad Preprint\quad \href{https://doi.org/10.5281/zenodo.25606621}{DOI 10.5281/zenodo.25606621}}
\keywords{twisted cubic, branch divisor, cubic cover, finite field, additive basis}
\hypersetup{pdftitle={Cubic Branch Descent and Sums of Twisted Cubics},pdfauthor={C. M. Hong}}
\begin{document}
\begin{abstract}
A degree-three rational cover with four simple branch values usually admits several geometric reconstructions. For ordered sums of three affine images of the twisted cubic, we show that the nonlinear branch surface determines the degree-three cover over the fixed target. The result holds in characteristic zero and in characteristic greater than three. We classify the addition maps of degrees two and three, determine the complete degree spectrum \(2,\ldots,18,27\), and give a reconstruction algorithm. For general cubic branch data, the four geometric choices correspond to the roots of a quartic. In the additive families exactly one choice is rational over the field of the first two target coordinates. Over finite fields we count simultaneous omissions of quadratic, cubic and diagonal sums, including a collision in characteristic five. We deduce that in any covering union of affine twisted cubics of third energy \(O(q^3)\), a positive proportion of targets require sums of addition degree at least four.

\end{abstract}
\maketitle

\section{Introduction}\label{introduction}

Given three parametrized space curves, the branch surface of their addition map records where generic decompositions coalesce. Does that surface determine the decompositions over the function field of the target? For a degree-three sum of affine twisted cubics it determines the cover. This fact also controls rational representability over finite fields. Two such sums with the same branch surface agree away from a lower-dimensional exceptional set, while sums with distinct surfaces disagree on an asymptotic fraction \(4/9\) of the targets.

In the classical degree-three Hurwitz problem with four simple branch values there are four geometric solutions up to source automorphism \cite[Example 6.1]{O}. We ask which of these solutions are defined over the function field of a moving branch configuration. For a degree-three sum map in our classification the answer is exactly one. \hyperlink{hitres6}{Proposition 5.1} gives the general arithmetic reason, a noncube condition over that field. To apply this criterion we classify the degree-three maps, recover a distinguished direction from their branch surface, and verify the noncube condition for every member of both families, including the exceptional centered case. Section 5.3 gives a second proof. It reads off the unknown scale from the leading terms of two polynomials, bypassing the quartic invariant.

Let \(k\) have characteristic zero or \(p>3\). Write \[
 \gamma_i(t)=P_it^3+Q_it^2+R_it+S_i,\qquad
 \sigma(x_1,x_2,x_3)=\sum_{i=1}^3\gamma_i(x_i),
\] where \((P_i,Q_i,R_i)\) is a basis of \(k^3\) for each \(i\). We use the term twisted cubic for these affine parametrized curves. We work with ordered parameters, even for coincident curves. The degree is the function-field degree after extending the constants to \(\bar k\). Equivalence of covers means isomorphism of the generic extensions over the \textbf{fixed target}, defined over \(k\). Separate reparametrizations, permutations and affine target changes will be used in normal forms. We compare branch equations in the common target. By a branch divisor we mean a prime divisor at which the normalization in the generic field extension ramifies.

\pdfbookmark[2]{Theorem A}{res1}\hypertarget{hitres1}{}
\begin{statement4}[spectrum and classification]

The possible degrees are exactly \[
             2,3,4,\ldots,18,\quad 27.
\] There is a bounded linear algebra test for the degree of any triple over the algebraic closure. Maps of degree two have the signed form of Section 3 with two free linear coefficients. Maps of degree three have precisely the two types I and II of that section, allowing different parameters within a type to describe equivalent maps.

\end{statement4}

\pdfbookmark[2]{Theorem B}{res2}\hypertarget{hitres2}{}
\begin{statement5}[inverse branch problem]

For degree three there is a unique nonlinear irreducible affine branch divisor \(\mathcal D\). Two such maps are equivalent if and only if their \(\mathcal D\) agree. Given a reduced defining polynomial of this surface, one can recover an equation of the cover over the original field. In coordinates adapted to its intrinsic flag, two or four leading coefficients of the centered branch data determine the missing scale parameter when \(B\ne0\). Section 5.3 gives explicit formulas, including a separate inverse for \(B=0\). The flag itself is recovered from the polynomial. The construction recovers the generic cover. It makes no uniqueness assertion for the three input parametrizations.

\end{statement5}

\pdfbookmark[2]{Theorem C}{res3}\hypertarget{hitres3}{}
\begin{statement6}[mixed omissions]

Let \(k=\mathbb F_q\). Allow the following three kinds of sums, and denote their rational images by \(\mathcal S_i\).

\begin{itemize}
\tightlist
\item
  Type Q comprises all ordered degree-two maps.
\item
  Type C comprises all ordered degree-three maps.
\item
  Type S comprises translates of sums of three copies of any one affine twisted cubic. These have ordered degree six.
\end{itemize}

For each map use its nonlinear branch surface. Group a list of \(m\ge1\) maps by equality of surfaces. Write \(r\) for the number of groups. The table assigns two numbers to each group, depending on the types present, ignoring repetitions.

\begingroup\normalfont\small\begin{longtable}[]{@{}llcc@{}}
\toprule\noalign{}
Types present & Condition & \(\mu\) & \(\nu\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Q & any & \(1/2\) & \(1\) \\
C & any & \(1/3\) & \(4/3\) \\
S & any & \(5/6\) & \(5/3\) \\
Q and S & \(q=5^{2j}\) & \(1/2\) & \(1\) \\
Q and S & \(q=5^{2j+1}\) & \(1/3\) & \(4/3\) \\
\end{longtable}\endgroup

These are all possibilities. Put \(\mu_*=\prod\mu\) and \(\nu_*=\prod\nu\) over the groups. Then \[
 \left|q^{-3}\#\left(\mathbb F_q^3\setminus\bigcup_{i=1}^m\mathcal S_i\right)
     -\mu_*\right|
 \ \le\ \frac{20m\,\nu_*}{\sqrt q}+\frac{500m^2}{q}.
 \tag{1}
\] The bound holds for every choice of affine positions. For a list consisting only of type C, \(r\) distinct branch surfaces give main term \(3^{-r}\) even if the original list has repetitions. Section 7 gives a version for other joint conditions on the inverse images.

\end{statement6}

\pdfbookmark[2]{Corollary D}{res4}\hypertarget{hitres4}{}
\begin{statement11}[covering and image disagreement]

Any covering by the allowed sums requires at least \((1/4-o(1))\log_2 q\) maps. Order \(\log q\) is sufficient using cubic maps alone. If one instead counts input curves and permits only the allowed triples from them, the optimal order is \((\log q)^{1/3}\), also attainable with cubic maps alone. The least ordered third energy for a union covering by allowed triples has order \(q^3(\log q)^2\). Section 8.2 quantifies what other triples must contribute if energy is only \(O(q^3)\). For two type C maps the fraction of targets covered by exactly one is \(O(q^{-1})\) for equivalent covers and \(4/9+O(q^{-1/2})\) otherwise, with explicit bounds below.

\end{statement11}

\subsection{Relation to earlier work}\label{relation-to-earlier-work}

Friedenberg, Oneto and Williams \cite{FOW} study algebraic Minkowski sums, including their geometry as images. Here all the maps are dominant. The quantities of interest are the degree, the generic extension and the rational image. The branch problem is related to the classical inverse problem for covers \cite{O} and to algorithms for recovering plane curves from branch points \cite{A}. Mattarei and Pizzato \cite{MP} study equivalence of cubic rational functions under changes of both projective lines. We fix the target and work over its two-variable quotient field. Section 5 separates the general cubic descent calculation from the special geometry of the additive family.

For finite-field covering the nearest comparison is the signed-translate work of Cinna Davis and OpenAI Codex \cite[Theorems 1 and 2]{D}. Their simultaneous splitting estimate gives a logarithmic threshold for tests from a fixed signed moment curve, and a threshold of order \((\log q)^{1/3}\) for the number of copies at order three. They also obtain energy of order \(q^3(\log q)^2\) in that family. With equal signs the ordered maps are type S, and with mixed signs they are the zero-linear-perturbation case of type Q. For distinct tests in their setting the omission factors are \(5/6\) and \(1/2\). We use their offset strategy for counting input curves. Our setting permits independently chosen affine frames, additional type Q maps and the two cubic families. This introduces the need to identify coinciding covers and to analyze coexistence of different degrees on one branch surface. The proof of (1) gives explicit constants without a growing-dimensional point estimate.

The motivation from Erdős problem 1192 \cite{E} is that a single such curve has ordered third energy at most \(6q^3\) by Newton's identities. The present restrictions are on which sums may be used. A union of curves can have mixed maps of many other degrees. \hyperlink{hitres11}{Theorem 8.1} forces the remaining maps to supply a positive fraction of the space under a linear energy bound. It leaves the unrestricted integer problem open.

\par\smallskip\noindent\textbf{Relation to the companion paper.} \emph{Sharp Omission Bounds for Sums of Curves and Quadratic Moment Graphs} \cite{Sharp} studies all summand triples under joint tangent-direction hypotheses in larger characteristic. The present paper allows arbitrary placements for Q, C and S, works down to characteristic five, and gives the individual omission factors even for coincident branch surfaces. The two proofs are independent. The companion's example attaining \(3^{-m}\) comes from Family I here with \(z=1,E=1,F=1,G=0\).

\subsection{Proof outline}\label{proof-outline}

Sections 2 and 3 reduce small degree to a conic with two poles. The pole orders determine the normal forms. Section 4 extracts the affine flag and the finite branch cubic. Section 5 gives the general descent calculation and a direct coefficient inverse for the two families. Section 6 compares the other two types. Section 7 proves (1) by restricting all maps to the same random line. For each cubic, failure of transitivity on a transverse line forces an atypical average number of rational roots. Pairwise independence of points on a random parametrized line bounds this exceptional probability. Section 8 treats the consequences and Section 9 describes the computational checks. For an example of the distinction between degree and the length of a particular fiber, see \hyperlink{strata14}{Proposition 3.1}. A reader interested in inversion alone can begin with Section 5.1.

\paragraph{Two ways to use the classification.}
For the inverse problem the input is a polynomial defining a surface in the target. Section 4 recovers the projection direction before Section 5 reconstructs a field extension. This order matters because a normal form uses coordinates that the input polynomial does not specify. For the counting problem the input is a list of maps in common coordinates. A repeated cover contributes just one condition. A repeated branch component can require a different calculation, as the characteristic-five example in Section 6 shows.

\section{All degrees and a decision rule}\label{all-degrees-and-a-decision-rule}

\par\smallskip\noindent\textbf{Generic separability.} Extend the constants to an algebraic closure. The coefficients of the derivative of \(\gamma_i\) are \(3P_i,2Q_i,R_i\). As \(2,3\) are units, no nonzero linear functional kills this polynomial vector identically. Its values therefore span the entire vector space. Choose the first value nonzero, the second off its line and the third off their plane. The three parameters are independent choices. Thus the Jacobian determinant of \(\sigma\) is a nonzero polynomial. The Jacobian criterion gives an étale open with open image. Equal dimension and dominance give a finite extension of function fields, separable by this same differential test. Translations of individual summands only translate the output and preserve the degree.

\subsection{Intersection rule}\label{intersection-rule}

In ranks outside the common flag case below, choose output forms as specified in Section 2.2 with degrees \(d_1,d_2,d_3\). Homogenize each equation separately against independent indeterminates for its target, with homogenizing variable \(s\). In every case the first two equations have finite intersection at infinity in the plane \(s=0\). The three projective equations therefore have a zero-dimensional intersection over the generic target. Write \(Z\) for the common zeros at infinity of their three top forms. Then the exact answer is \[
 d_1d_2d_3-\sum_{P\in Z}\ell_P .
\] Here \(\ell_P\) is computed exclusively from coefficients by the following bounded matrix test. In a chart at \(P\), translate \(P\) to the origin. Put \(N=d_1d_2d_3\). In three local variables retain monomials of degree below \(N\). The rows are the coefficient vectors of the three local equations multiplied by each retained monomial, truncated at \(N\). Subtract the rank over the rational function field of the three targets from \(\binom{N+2}{3}\) to get \(\ell_P\).

There are two different local lengths in this argument. The subtraction uses the three equations in a three-dimensional chart. \hyperlink{hitres5}{Lemma 2.1} below uses only the first two equations restricted to the plane at infinity. For the subtraction, write the three generic values as independent transcendentals. The affine intersection is zero-dimensional by generic finiteness, and the boundary is contained in the finite intersection of the first two top forms. Projective Bézout for a proper complete intersection thus gives total scheme length \(N\). The degree is the affine part of this length since the generic fiber is the spectrum of the source field over the target field. Extending constants to split the boundary points does not alter the total dimension of a finite algebra after scalar extension.

Let \(K\) be the rational function field in the three independent target coordinates, enlarging the constants to define the chosen point at infinity. Let \(R=K[u,v,w]_{(u,v,w)}\) be the local ring of an affine chart centered there and let \(I\) be the ideal of the three dehomogenized equations. Put \(A=R/I\) with maximal ideal \(\mathcal N\). The global Bézout bound gives \(\operatorname{length}(A)\le N=d_1d_2d_3\). Until it reaches zero, the sequence \(A,\mathcal N,\mathcal N^2,\ldots\) drops strictly at every step by Nakayama's lemma. Hence \(\mathcal N^N=0\).

More explicitly, if \(\mathcal N^j=\mathcal N^{j+1}\) then the finitely generated \(A\)-module \(\mathcal N^j\) equals its maximal-ideal multiple. Nakayama's lemma \cite{Nak} makes it zero. Each strict inclusion before that consumes at least one unit of length, proving the asserted uniform truncation.

Consequently adding \((u,v,w)^N\) to the equations preserves the entire local algebra. The quotient of \(R\) by \((u,v,w)^N\) has the usual truncated polynomial description. In the truncated polynomial ring every polynomial with nonzero constant term is already a unit by the finite geometric series. Localization therefore makes no further change. Its monomial basis has \(\binom{N+2}{3}\) elements. The span of the truncated monomial multiples of the three equations is precisely their ideal in this ring. The dimension of the quotient, hence the local length, equals the basis size minus the indicated rank. Subtracting all these lengths from the projective Bézout length gives the affine length over the generic target, which is the desired degree.

\pdfbookmark[2]{Lemma 2.1}{res5}\hypertarget{hitres5}{}
\begin{statement27}[degree from the boundary]

Let the first two top forms cut a finite scheme \(Z_{12}\) in the plane at infinity. At a point \(P\) where the third top form is nonzero the contribution to the degree is \(d_3\operatorname{length}(\mathcal O_{Z_{12},P})\). The sum of these contributions is a lower bound, with equality if the third top form is nowhere zero on \(Z_{12}\).

\end{statement27}

\noindent\emph{Proof.} \textbf{2.1a. Generic section.} Write \(F_i\) for the outputs. Over the algebraic closure of the rational function field in the first two target values, the affine section is one-dimensional by the fiber dimension theorem. The complement of the full-rank Jacobian open has dimension at most two. A component of that complement failing to dominate the target plane misses the generic fiber. A dominating component has generic fiber of dimension at most zero. These dimension bounds persist under algebraic field extension. Every component of the section has dimension at least one by the height theorem applied to two equations in three variables. Thus each meets the full-rank open. There the first two differentials are independent, so the section is smooth there. The third differential restricts nontrivially to their common kernel by full rank.

\textbf{2.1b. Compactifying without extra components.} The projective section by the separate homogenizations has no curve contained at infinity by finiteness of \(Z_{12}\). Its components have dimension one and the equations have codimension two. In the regular ambient local rings the two equations therefore form a regular sequence \cite{Reg}. Their quotient is Cohen--Macaulay and has no embedded associated primes. The smooth open of 2.1a meets each component. If a nonzero nilradical remained, it would have an associated prime of the ring, necessarily minimal. Localization there would contradict generic reducedness. The section is therefore reduced and is the closure of the affine section. Its intersection with the hyperplane at infinity is the scheme \(Z_{12}\) of total length \(d_1d_2\) by plane Bézout.

\textbf{2.1c. From degree to pole orders.} Normalize each component. Normalization of a curve of finite type over a field is finite \cite{Norm} and gives a disjoint union of smooth curves over the algebraically closed base. The third output is nonconstant on every component by 2.1a. It extends to a finite map to the projective line on each normalized component \cite{Curve}. Its degree is the degree of the pullback of infinity, the sum of pole orders. The generic third target avoids the images of the finitely many singular and boundary points, so taking the sum of these degrees counts precisely the original generic fiber, including multiplicities. All poles belong to the boundary since \(F_3\) is regular on the affine section.

\textbf{2.1d. Length at a singular point.} Write \(O\) for the local ring of the projective section at a boundary point and \(\widetilde O\) for its semilocal normalization. The inclusion \(O\to\widetilde O\) is injective by reducedness. Its cokernel \(Q\) is finite by \cite{Norm} and supported at the closed point because it vanishes at the generic points of all branches. Hence \(Q\) has finite length. A local equation \(\pi\) of infinity lies in no minimal prime and is a nonzerodivisor on both rings. Apply multiplication by \(\pi\) to the short exact sequence \(0\to O\to\widetilde O\to Q\to0\). The snake lemma, with the kernels on the first two modules zero, gives

\[
 0\longrightarrow Q[\pi]\longrightarrow O/\pi O
 \longrightarrow\widetilde O/\pi\widetilde O
 \longrightarrow Q/\pi Q\longrightarrow0 .
\]

In the exact sequence for the endomorphism \(\pi:Q\to Q\), additivity of length gives \(\operatorname{length}Q[\pi]=\operatorname{length}(Q/\pi Q)\). The middle terms in the displayed sequence therefore have equal length. The normalized quotient is Artinian and splits as the product of its localizations at the points above the chosen boundary point. Each local ring before quotienting is a discrete valuation ring. A uniformizer filtration gives \(\operatorname{ord}_R(\pi)\) copies of the residue field at a branch \(R\). These fields are the algebraically closed base. Consequently \[
      \operatorname{length}(O/\pi O)
         =\sum_{R\text{ above }P}\operatorname{ord}_R(\pi).
\]

\textbf{2.1e. The contribution of a branch.} In this chart the third rational function is \(N_3/\pi^{d_3}\) with \(N_3\) regular. The contribution at \(R\) is exactly \[
 \max\{0,\ d_3\operatorname{ord}_R(\pi)-\operatorname{ord}_R(N_3)\}.
\] When the top form is nonzero at \(P\) the second order is zero on every branch above \(P\). Summing then gives precisely the claimed multiple of the plane length. At a zero of the numerator the maximum is still nonnegative, and may be strictly positive. Dropping those terms gives the lower bound. This proves the equality assertion as well. \qed

\subsection{Leading directions}\label{leading-directions}

\par\smallskip\noindent\textbf{Cubic directions of rank three.} The three cubic leading forms have no common projective zero, so the degree is 27.

\par\smallskip\noindent\textbf{Cubic directions of rank two.} Take two cubic projections independent on their span and a third projection annihilating it. Write \(e=1\) or 2 for the degree of the third coordinate. The two leading equations at infinity say that \((x^3,y^3,z^3)\) lies along the unique relation between the three cubic vectors.

If the relation has full support, set \(x=1\). The two equations become \(y^3=\lambda,z^3=\mu\) with \(\lambda\mu\ne0\). There are nine reduced points since both cubic derivatives are nonzero there. The other top form is \(A+B y^e+C z^e\) for \(e=1\) or \(2\). If \(C\ne0\), fixing \(y\) allows at most one \(z\), since the \(e\)th power is injective on the three cube roots of \(\mu\). If \(C=0\) and \(B\ne0\), interchange \(y,z\). If both vanish the constant is nonzero. Hence at least six points contribute \(e\) each by \hyperlink{hitres5}{Lemma 2.1}.

If the first two cubic vectors are parallel, the same chart gives \(y^3=\lambda\ne0,z^3=0\). The three local rings at infinity are each isomorphic to \(\bar k[z]/(z^3)\) after splitting the simple \(y\) roots. If \(A,B\) are not both zero, \(A+B y^e\) is nonzero at two or more of the three roots. These points contribute at least \(2\cdot3e\). In the linear case the projection kills all cubic and quadratic vectors. It must be nonzero on the linear vector of every slot because the three coefficient vectors there are a basis. This leaves only the following quadratic exception.

\par\smallskip\noindent\textbf{The exceptional rank-two case.} Let \(P_1,P_2\) be parallel cubic vectors, and let \(P_3\) be independent of them. Suppose a linear form \(U\) killing the cubic span has quadratic part \(\alpha z^2\) with \(\alpha\ne0\). Choose \(V\) killing \(P_3\) and nonzero on \(P_1\), and \(W\) killing \(P_1\) and nonzero on \(P_3\). Then \(U,V,W\) are independent target coordinates, evaluated below on the sum map.

At infinity the generic \(U,V\) section has equations \(z^2=0\) and \(\beta x^3+\gamma y^3=0\) with \(\beta\gamma\ne0\). In the chart \(x=1\) its three points \((1,\lambda,0)\), where \(\lambda^3=-\beta/\gamma\), each have length two. The cubic roots are simple in the assumed characteristics. On any normalized branch over such a point the affine \(x,y\) have the same pole order \(j>0\) and \(y/x\) has residue \(\lambda\). If \(z\) has pole order \(k>0\), the equation for \(U\) forces \(2k\le j\), since otherwise the \(z^2\) term has strictly larger order than every linear term. Set \(k=0\) if \(z\) is finite.

\par\smallskip\noindent\textbf{The leading term on each branch.} The coefficients \(b_1,b_2\) of \(x^2,y^2\) in \(W\) are nonzero. Each corresponding quadratic vector is in \(\ker U=\langle P_1,P_3\rangle\) and independent of its own cubic vector, so its \(P_3\) coefficient is nonzero. The ratios of distinct cube roots of the same nonzero number cannot have square one. Hence at most one \(\lambda\) has \(b_1+b_2\lambda^2=0\). At either of the other points, divide \(W\) by \(x^2\). Its quadratic part in \(x,y\) has residue \(b_1+b_2\lambda^2\). The \(z^3\) term had pole order at most \(3j/2<2j\), while \(z^2\) and every linear term had order at most \(j\). All have zero residue after division. There are no mixed monomials because each slot is univariate. Thus \(W\) has pole order exactly \(2j\) on each branch considered.

\par\smallskip\noindent\textbf{Summing without a smoothness assumption.} In the chart where the homogeneous \(x\) coordinate is one, the affine coordinate \(x\) is the reciprocal of the boundary parameter. Hence \(j=\operatorname{ord}_R(\pi)\). By 2.1d the \(j\) above each of these two boundary points sum to two. A single branch of order two and two branches of order one both give total pole order four for \(W\). The two points together yield at least eight. No assumption on the third point is required.

\par\smallskip\noindent\textbf{Cubic directions of rank one.} Every quadratic vector is nonzero modulo the common cubic line by the basis assumption. Suppose their images span the two-dimensional quotient. The relation between them has support two or three. In the latter case two quadratic projections give \(y^2=\lambda,z^2=\mu\) with \(\lambda\mu\ne0\) in the chart \(x=1\). A cubic projection nonzero on the common line has values \(A\pm B\pm C\) with \(ABC\ne0\) at the four reduced points, after absorbing the chosen roots into the coefficients. Two zero values differing in just one sign force \(B=0\) or \(C=0\). Two differing in both signs force \(2A=0\). Both are impossible, so three points contribute at least nine. For support two use \(y^2=\lambda\ne0,z^2=0\). The two points have length two each and at least one of \(A+B,A-B\) is nonzero. This gives at least six.

For the rank-two cubic case the length rule gives degree at most 18, and in the rank-one cubic case with two independent quadratic projections at most 12. The lower estimates in both cases are at least six. The common flag case below has a separate exact rule.

It follows that a map of degree two or three requires a common cubic line and a common plane spanned by that line and each quadratic direction. Choose coordinates adapted to this flag. Each first coordinate is linear in its parameter. Separate affine reparametrizations, completing the squares in the second coordinate, put the sum in the form \[
 a=\sum c_i x_i,\qquad b=\sum c_i x_i^2,\qquad
 w=\sum(d_i x_i^3+e_i x_i^2+f_i x_i),\qquad c_i d_i\ne0.
\] Indeed for coefficients \(\alpha t,\beta t^2+\gamma t\) one shifts \(t\) to remove the linear term in the second coordinate and scales it by \(\alpha/\beta\) so the two coefficients agree.

Put \(\langle x,y\rangle=\sum c_i x_i y_i\), write \(\mathbf1=(1,1,1)\) and use coordinatewise powers of vectors. If \(\sum c_i=0\), take \(v\in\mathbf1^\perp\) of nonzero norm \(Q\), and select \(z\) with \(\langle z,\mathbf1\rangle=a,\ \langle z,v\rangle=0\). A generic fiber of the first two equations is \[
 x=z+tv+(b-\langle z,z\rangle-Qt^2)\mathbf1/(2a).
\] To check the polynomial degree write \(x_i=\rho t^2+v_it+z'_i\) with \(\rho=-Q/(2a)\) and \(\langle z',\mathbf1\rangle=a\). The coefficients of \(t^6,t^5\) are \(\rho^3 d\cdot\mathbf1\) and \(3\rho^2d\cdot v\). If they vanish, \(d=\lambda c\) since \(\mathbf1,v\) span the plane annihilated by \(c\). The fourth coefficient becomes \[
 3\rho^2\lambda a+3\rho\lambda Q+\rho^2\sum_i e_i
       =\rho^2\Big(\sum_i e_i-3\lambda a\Big)\ne0 .
\] Here \(\lambda\) is nonzero, and the free target \(a\) prevents an identity. Thus the degree is six, five or four according to the first surviving coefficient. When the sum of the \(c_i\) is nonzero normalize it to one by rescaling the first two output coordinates by the same factor.

\section{Classification on the conic}\label{classification-on-the-conic}

The plane \(\mathbf1^\perp\) is nondegenerate and has two isotropic lines over the algebraic closure. For representatives \(v,r\) the generic fiber is \[
 x=a\mathbf1+tv+(h/t)r,\qquad
 h=(b-a^2)/(2\langle v,r\rangle).
\] \textbf{Reading the poles.} The nondegenerate binary form has two distinct isotropic lines over the algebraic closure since \(2\) is invertible. They pair nontrivially, as otherwise their span would lie in the radical. In the basis \(\mathbf1,v,r\) the first target equation fixes the coefficient of \(\mathbf1\) and the second fixes the product of the other two coefficients to be \(h\). Hence \(t\) and \(h/t\) give inverse coordinates on the generic conic. At \(t=0\) the coefficients of \((h/t)^3,(h/t)^2,h/t\) in \(w\) are respectively \[
 \begin{aligned}
 D_3(r)&=d\cdot r^3,\\
 D_2(r)&=3a\,d\cdot r^2+e\cdot r^2,\\
 D_1(r)&=3a^2 d\cdot r+3h\,d\cdot(r^2 v)+2a\,e\cdot r+f\cdot r .
 \end{aligned}
\] The other end is obtained by exchanging \(v,r\) and using \(h/t\) as parameter. Since \(a,h\) are independent, vanishing of the first two coefficients means \[
 d\cdot r^3=d\cdot r^2=e\cdot r^2=0.
\] If \(D_1\) vanished too, independence of \(a,h\) would additionally give \(d\cdot r=d\cdot(r^2v)=0\). With distinct nonzero entries the matrix whose rows are \(r,r^2,r^3\) has determinant equal up to sign to \(\prod r_i\prod_{i<j}(r_i-r_j)\), contrary to \(d\ne0\). If the support has just one element, orthogonality to \(\mathbf1\) fails. If it has two, subtracting \(r_1\) times the first weighted moment from the second forces \(c_2r_2(r_2-r_1)=0\) after relabeling. With full support and \(r_1=r_2\) the same subtraction gives \(c_3r_3(r_3-r_1)=0\). Three equal nonzero entries violate \(\sum c_i=1\) and the first moment. The only remaining case is \(r=(1,1,0)\) up to scaling and permutation, with \(c_1=-c_2\). Then \(d_1=-d_2\). If \(v_1=v_2\), orthogonality gives \(v_3=0\), contrary to the two lines being different. Thus \(d\cdot(r^2v)=d_1(v_1-v_2)\ne0\). Both ends must be poles.

For the degree add the largest exponent of \(t\) to the largest exponent of \(1/t\), omitting identically zero coefficients in the rational function field. This gives a degree between two and six.

\subsection{The quadratic case}\label{the-quadratic-case}

For degree two both pole orders must be one. Thus \(d,e\) annihilate \(r^2,v^2\), and \(d\) also annihilates \(r^3,v^3\). The two square vectors are independent. Otherwise after rescaling, \(v_i=\pm r_i\) on the common support. Both sign classes occur and one is a singleton. Adding or subtracting the equations \(\langle\mathbf1,r\rangle=\langle\mathbf1,v\rangle=0\) then forces the entry on that singleton to be zero. This is impossible. Since \(c\) also annihilates both square vectors, \(d,e\) are multiples of \(c\). Scale \(w\) and shear by \(b\) to take \(d=c,e=0\).

The moment identities \(\sum c_i r_i^j=0\) for \(j=1,2\) and \(\sum c_i=1\) give \(\sum c_i r_i^3=r_1r_2r_3\), by the cubic with roots \(r_i\). The analogous identity holds for \(v\). Each isotropic vector therefore has a zero entry. The other two entries are equal and their weights opposite. Since the two lines are distinct, the two opposite pairs are different. After permutation the weights are \((1,1,-1)\). A shear by \(a\) removes the last linear coefficient. We obtain \[
 a=x+y-z,\quad b=x^2+y^2-z^2,\quad
 w=x^3+y^3-z^3+F x+G y .
\] Put \(h=(a^2-b)/2\). Substitution of \(x=a+t,y=a+h/t,z=a+t+h/t\) gives \[
 w=a^3-6ah+(F+G)a+(F-3h)t+h(G-3h)/t .
 \tag{2}
\] Both poles occur for every \(F,G\). These coordinates are defined over \(k\).

\subsection{The cubic case}\label{the-cubic-case}

For degree three the orders must be 1 at \(r\) and 2 at \(v\), in some order. In addition to \(d\cdot r^3=d\cdot r^2=e\cdot r^2=0\) one needs \(d\cdot v^3=0\) and the coefficient at order two at \(v\) nonzero as a function of \(a\). The two lines split over a separable extension of degree at most two, since the binary form is nondegenerate in odd characteristic. Distinct pole orders preclude interchange by Galois, so each line is defined over the ground field. In particular the parameters used to label the two ends descend even when the ground field is imperfect.

\subsubsection*{Family I. One zero entry at the simple pole}\label{family-i.-one-zero-entry-at-the-simple-pole}

Take \(c=(1/z,-1/z,1)\) with \(z\ne0\) and \(z^2\ne-3\), \(r=(1,1,0)\) and \(v=((1-z)/2,(1+z)/2,1)\). Write \(m_0=(z^2-1)/4\). The second exclusion is precisely \(1+m_0\ne0\), required for the third input to remain a twisted cubic. Up to scaling \(w\) and adding multiples of \(a,b\), the last coordinate is \[
 w=(x_1^3-x_2^3)/z+(1+m_0)x_3^3+E x_3^2+F x_1+G x_2.
\] The equations at \(r\) give \(d_1=-d_2\) and \(e_1=-e_2\). Normalize \(d_1=1/z\). The other isotropic line has \(v_3\ne0\). Taking \(v_3=1\) gives \(v_1-v_2=-z\) and \(v_1^2-v_2^2=-z\), hence \(v_1+v_2=1\). The cubic equation at \(v\) gives \(d_3=(v_2^3-v_1^3)/z=(3+z^2)/4=1+m_0\), necessarily nonzero. Subtracting \(ze_1 b\) removes the first two quadratic terms, and subtracting the current third linear coefficient times \(a\) removes the last linear term. Now \(\langle v,r\rangle=-1\). With \(h=(a^2-b)/2\), the coefficients of the Laurent expansion \(w=At^2+Bt+C+D/t\) are as follows. The coefficient \(A\) must be nonzero as a polynomial, equivalent to \((m_0,E)\ne(0,0)\). \[
\begin{aligned}
 A&=3m_0a+E,\\
 B&=3m_0a^2+2Ea+(F(1-z)+G(1+z))/2-3h,\\
 C&=(1+m_0)a^3+Ea^2+(F+G)a-6ah,\\
 D&=h(F+G-3h).
\end{aligned}
\]

\subsubsection*{Family II. All entries at the simple pole are nonzero}\label{family-ii.-all-entries-at-the-simple-pole-are-nonzero}

The entries are distinct by the support argument above. Initially put \(S=\sum r_i\), \(P=\sum_{i<j}r_ir_j\), \(U=\prod r_i\). Each \(r_i\) satisfies \(r_i^3=Sr_i^2-Pr_i+U\). Multiplication by \(c_ir_i^j\) and summation give the recurrence \[
 M_{j+3}=S M_{j+2}-P M_{j+1}+U M_j,\qquad M_j=\sum c_i r_i^j.
\] Starting at \((M_0,M_1,M_2)=(1,0,0)\) gives \(M_3=U,M_4=SU,M_5=(S^2-P)U\). For \(v_i=r_i(S-2r_i)\), the first moment is \(SM_1-2M_2=0\), the second is \(S^2M_2-4SM_3+4M_4=0\), and \(\langle r,v\rangle=SM_2-2M_3=-2U\ne0\). This is the other line. The vectors \((d_ir_i^2)\) and \((c_ir_i)\) both annihilate \(\mathbf1,r\) under the ordinary dot product. That annihilator has dimension one, so \(d_i\) is proportional to \(c_i/r_i\). Expand \(r_i^2(S-2r_i)^3\) and use \(M_2=0\). The equation \(d\cdot v^3=0\) becomes \[
 -6S^2 M_3+12S M_4-8M_5=-2(S^2-4P)U=0 .
\] Now \(S^2=4P\). The sum of the \(v_i\) is \(S^2-2(S^2-2P)=0\). Also \(v_i^2=4r_i^2(r_i^2-Sr_i+P)=4Ur_i\). Thus none of the \(v_i\) vanish and even their squares are distinct. Set \(T=\prod v_i\) and rescale the representative of the first line to \(r_i=v_i^2/T\). The \(v_i\) are roots of \(X^3+gT X-T\) with \(g=\sum_{i<j}v_iv_j/T\). On polynomials of degree at most two the functional \(\sum c_i f(v_i)\) agrees with evaluation at zero because it agrees on \(1,X,X^2\). Lagrange interpolation therefore gives \[
             c_i=\prod_{j\ne i}\frac{-v_j}{v_i-v_j}\ne0 .
\] The root equation gives \(\sum c_i v_i^3=T\), verifying \(\langle v,r\rangle=1\) after rescaling.

After scaling \(w\) take \(d_i=c_i/v_i^2\). Both \(c\) and \(d\) annihilate \(r^2\) and are independent since \(d_i/c_i\) is proportional to \(1/r_i\). The condition \(e\cdot r^2=0\) puts \(e\) in the span of \(c,d\), so after a shear take \(e=E d\). Here \(\langle v,r\rangle=1\) and \(h=(b-a^2)/2\). Put \(F=f\cdot v,\ G=f\cdot\mathbf1,\ J=f\cdot r\). With the same Laurent form as in Family I, \[
\begin{aligned}
 A&=3a+E,\qquad B=3ga^2+2Ega+F,\\
 C&=g^2 a^3+Eg^2a^2+Ga,\qquad
 D=h((3a^2+2Ea+3h)/T+J).
\end{aligned}
\] For a direct check take the constant coefficient of the reduced polynomial modulo \(X^3+gTX-T\). This realizes weighted evaluation. The inverse \(X^{-1}=(X^2+gT)/T\) has average \(g\), and \(X^{-2}\) has average \(g^2\) since \(X^4=TX-gTX^2\). Insert \(x=a+tX+hX^2/(Tt)\) into \(X^{-2}(x^3+Ex^2)\). The coefficients of \(t^3,t^{-3}\) have averages proportional to those of \(X,X^4\), and the coefficient of \(t^{-2}\) to that of \(X^2\). They vanish. The \(t^2\) term has average \(3a+E\) and the \(t\) term has average \((3a^2+2Ea)g\). The mixed contribution to the constant term contains the average of \(X\), leaving \((a^3+Ea^2)g^2\). The inverse-linear term has average \(h(3a^2+2Ea)/T+3h^2/T\). Adding the three linear coefficients gives the formulas. Conversely the interpolation weights make \(v\) and \(v^2/T\) the two isotropic directions with pairing one, since the average of \(X^4\) vanishes. In both families \(AD\ne0\) generically, so the claimed orders actually occur. No uniqueness of parameter tuples is asserted.

\subsection{Witnesses for every degree}\label{witnesses-for-every-degree}

Here triples of polynomials give the three output coordinates. For each variable individually the columns of its linear, quadratic and cubic coefficients must form a basis. In the first five examples the matrices are triangular up to ordering with nonzero entries on the diagonal. For degree seven each variable has a linear term only in the last output, and its quadratic and cubic columns are independent in the first two. For degrees eight through twelve the linear and quadratic columns projected to the first two rows form a basis and the cubic coefficient in the third row is nonzero. For degrees thirteen through eighteen the \(x,y\) columns for the linear and cubic terms are independent on the first two rows and their squares occur in the third. For \(z\) in degrees thirteen through fifteen and eighteen the three powers occur in distinct rows. In degrees sixteen and seventeen its linear and cubic terms are independent in the first two rows and the square is in the third. The final example is a permutation of powers in each slot.

We use two rules for local losses. When two equations have invertible Jacobian in two chart variables, the formal implicit function theorem eliminates them, leaving the length of a one-variable quotient. That length is the order of the first nonzero term of the remaining equation. In a two-variable complete local ring, two equations with relatively prime homogeneous initial forms of degrees \(i,j\) have length \(ij\). To check the second rule, a cancellation of the lowest terms of two multiples gives a syzygy between the initial forms. Coprimality makes it a multiple of the elementary syzygy \((G_0,-F_0)\). Subtract the corresponding multiple of \((G,-F)\) from the multipliers. This raises the canceled order and does not change the sum. Repeating up to the actual finite order of any nonzero sum shows that the initial ideal is generated by \(F_0,G_0\). The two-form regular sequence has Hilbert series \((1-t^i)(1-t^j)/(1-t)^2\), whose value at one is \(ij\). Completion preserves length by the finite maximal-ideal filtration.

For degrees \(2,3,4,5,6\) take \((x+y-z,x^2+y^2-z^2,x^3+y^3-z^3+Q)\) with \(Q\) respectively \[
 0,\quad x^2,\quad x^2+y^2,\quad x^3+y^2,\quad x^3+y^3 .
\] Under \(x=a+t,y=a+h/t,z=a+t+h/t\), \(2h=a^2-b\), the unmodified expression has orders \((1,1)\) at infinity and zero. The added terms give respectively \((1,1),(2,1),(2,2),(3,2),(3,3)\) for the resulting pair of pole orders. At the two ends only \(x\) and only \(y\), respectively, among these two variables have poles. Hence the higher terms cannot cancel.

For 7 take \((x^3-y^3+z^2,z^3-x^3+x^2+y^2,x+y+z)\). With \(x=1\) the top cubics give \(y^3=z^3=1\) and exactly two points satisfy the linear equation. Each costs one, since the independent target of the linear equation occurs at first order in \(s\) after solving the cubics.

For 8 and 9 use \[
 (y^2-x^2+z,\ z^2+x+\epsilon y,\ x^3-y^3+z^3),
 \qquad \epsilon=-1,\ 1
\] respectively. The first two top forms give \(y=\pm1,z=0\) with \(x=1\), and only \(y=1\) satisfies the cubic. Write \(\alpha,\beta,\gamma\) for the independent targets. Eliminate \(y\) by \(y^2=1-sz+\alpha s^2\), using the unit derivative \(2y\). The other equations become \(z^2+s(1+\epsilon y)-\beta s^2=0\) and \(1-y^3+z^3-\gamma s^3=0\). For \(\epsilon=1\) solve the former for \(s=-z^2/2+O(z^3)\). Then \(y=1+z^3/4+O(z^4)\) and the cubic starts with \(z^3/4\). This costs three. For \(\epsilon=-1\) the initial forms are \(z^2-\beta s^2\) and \(3s(z-\alpha s)/2\). Neither \(s\) nor \(z-\alpha s\) divides the first because \(\beta\ne\alpha^2\). By the second rule the loss is four. Subtracting from twelve gives eight and nine in the stated order.

For 10, 11 and 12 use \[
 (y^2-x^2+z,\ z^2-x^2+x+y,\ x^3+y^3+jz^3+e x^2)
\] with \((j,e)=(-2,-9/2),(-2,0),(1,0)\). The last case has no common zero at infinity. In the first two the only common point is \((1,1,1)\). With \(x=1\), \(y=1-s/2+O(s^2)\) and \(z=1-s+O(s^2)\). The cubic has first coefficient \(9/2+e\). At cancellation its second coefficient contains the first free target with coefficient \(3/2\).

For 13, 14 and 15 take \[
 (x^3-y^3+3z^2/2,\ z^3-x^3+x+y,\ x^2-y^2+u x+v z)
\] with \((u,v)=(-1,-1),(0,1),(-1,-2)\). In the chart \(x=1\) the two cubics give \(y^3=z^3=1\) at infinity. Only \(y=1\) also satisfies the quadratic. Write \(\zeta\) for the initial value of \(z\). The first equations give \(y=1+\zeta^2s/2+O(s^2)\) and \(z=\zeta+O(s^2)\). Thus the coefficient at order one of the quadratic is \(u+v\zeta-\zeta^2\). In the three cases this is respectively \(-(1+\zeta+\zeta^2)\), \(\zeta(1-\zeta)\) and \(-(1+\zeta)^2\). They vanish at two, one and zero cube roots of unity. In each cancellation the free quadratic target occurs with coefficient \(-1\) at the next order, and neither solved cubic involves it. The losses total \(5,4,3\) from eighteen. For 18 use the same first two outputs with third output \(x^2+y^2+z\). No cube root of unity has square \(-1\), so there is no loss.

For 16 and 17 take \[
 (x^3-y^3+z,\ z^3-x^3+x+y,\ x^2+y^2-2z^2+Lz)
\] with \(L=0,1\). The only point of loss is \((1,1,1)\) since two cube roots of unity sum to 2 only when both are 1 in the indicated characteristics. The first coefficient is \(L\) and the next contains the quadratic target. Finally \((x^3+y^2+z,y^3+z^2+x,z^3+x^2+y)\) gives 27. This proves Theorem A.

\subsection{How the degree-fourteen example specializes}\label{special}
The length calculation in the preceding subsection takes place over the generic target. Even when every affine fiber is finite, the length can drop on a proper closed set. In the example of degree fourteen one can see the entire drop at a single point at infinity.

\pdfbookmark[2]{Proposition 3.1}{strata-book}\hypertarget{strata14}{}
\begin{strata}[Lengths on a nested sequence of affine subspaces]
Let
\[
 F(x,y,z)=\bigl(x^3-y^3+\tfrac32 z^2,\ z^3-x^3+x+y,\ x^2-y^2+z\bigr).
\]
Over a field of characteristic zero or greater than three, every geometric fiber is finite. Its scheme length at the target \((a,b,w)\) is
\[
\begin{array}{c@{\qquad}l}
\toprule
\text{Length}&\text{Condition}\\
\midrule
14 &4w\ne1\\
13 &4w=1,\quad 4a\ne-3\\
12 &4w=1,\quad 4a=-3,\quad16b\ne-5\\
11 &4w=1,\quad 4a=-3,\quad16b=-5 .\\
\bottomrule
\end{array}
\]
\end{strata}
\begin{proof}
Homogenize the three equations separately, using \(s\) for the boundary coordinate. There is no point at infinity with \(x=0\), since that would force both \(y\) and \(z\) to vanish. In the chart \(x=1\) the equations become
\[
 y^3=1+\tfrac32z^2s-as^3,\qquad
 z^3=1-(1+y)s^2+bs^3,\qquad
 Q=1-y^2+zs-ws^2=0.
\]
The boundary points have \(y=1\), \(z=\zeta\), with \(\zeta^3=1\). The first two equations have invertible Jacobian in \(y,z\) at all three points. At each of the two with \(\zeta\ne1\), the coefficient of \(s\) in \(Q\) is \(\zeta-\zeta^2\ne0\), giving length one.

At the remaining point write \(y=\sum y_i s^i\), \(z=\sum z_i s^i\), with \(y_0=z_0=1\). At step \(i\) set \(y_i=z_i=0\) temporarily in the two equations. Subtract the coefficient of \(s^i\) in each left side minus right side, divided by three, to obtain its new coefficient. The terms involving the other series carry a positive power of \(s\), so this recursion is triangular. The following rows impose all preceding cancellations. They give the coefficients needed in \(Q\) through degree five.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c}
\toprule
 i & y_i & z_{i-1}& [s^i]Q\\
\midrule
 1 & 1/2 &1 & 0\\
 2 & -1/4 &0 & 1/4-w\\
 3 & -(8a+11)/24 &-2/3 &(4a+3)/6\\
 4 & (8b+1)/24 &(2b-1)/6 &-(16b+5)/48\\
 5 & -23/144 &-13/36 &-1/12\\
\bottomrule
\end{array}
\]
Indeed the last column is \(z_{i-1}-\sum_{j=0}^i y_jy_{i-j}-w\mathbf1_{i=2}\). Its final entry is nonzero in every allowed characteristic. Hence the local length is respectively \(2,3,4,5\). The projective intersection is finite since any positive-dimensional projective component must meet the boundary, where we have just shown that every point is isolated. Subtracting the three boundary lengths from \(3\cdot3\cdot2=18\) proves the table.
\end{proof}

For example, in characteristic eleven the target \((1,2,3)\) satisfies \(4w=1\) and \(4a\ne-3\). Its affine length is thirteen. Over \(\mathbb F_q\) the four rows contain \(q^3-q^2,\ q^2-q,\ q-1,\ 1\) rational targets, respectively. These counts classify targets by geometric length. They say nothing about how many points in an individual fiber are rational.

\section{Branch geometry in degree three}\label{branch-geometry-in-degree-three}

In this section \(C\) denotes the constant Laurent coefficient, distinguished from the type C label. Write \(L=C-w\). The equation of the generic fiber and its discriminant are \[
 A t^3+B t^2+L t+D=0,\qquad
 \Delta=B^2L^2-4AL^3-4B^3D-27A^2D^2+18ABLD .
\]

\par\smallskip\noindent\textbf{Irreducibility after removing content.} Over the algebraic closure of the constant field, put \(K=k(a,b)=k(a,h)\). The three finite critical points solve \[
 2At^3+Bt^2-D=0.
\] \textbf{4a. Ruling out a rational critical point.} A reducible cubic over a field has a root. Divide the critical equation by \(2A\), a unit in the coefficient field \(\bar k(a)\). A root in \(\bar k(a,h)\) would be integral over the polynomial ring \(\bar k(a)[h]\), and hence a polynomial in \(h\) because a polynomial ring over a field is integrally closed. In Family II the degree of \(B\) in \(h\) is at most zero. For a root of positive degree \(n\), \(2At^3\) has degree \(3n\) and no other term can cancel it, since \(2n<3n\) and \(\deg_h D=2\). For a constant root only \(D\) has degree two.

In Family I write \(B=B_0-3h\). A constant root has left side \(t^2(2At+B)\) of degree at most one and a root of degree \(n>1\) would give degree \(3n\). For a linear root the cubic leading coefficient must cancel, forcing \(t=3h/(2A)+v_0\). At \(h=0\) we have \(v_0^2(2Av_0+B_0)=0\). If the second factor vanishes then \(2At+B=0\) identically, contrary to \(D\ne0\). If \(v_0=0\), the coefficient of \(h^2\) gives \(9B_0/(4A^2)=-3\). Differentiating \(B_0=-4A^2/3\) with respect to \(a\) gives \(2A=-8AA'/3\). Since \(A\ne0\) this forces \(3m_0=-3/4\), hence \(z^2=0\), excluded. The cubic is irreducible in both cases. It is separable since its degree is three and its derivative is nonzero in these characteristics.

The critical values are distinct. In fact \[
 \operatorname{disc}_L(\Delta)=16D(B^3-27A^2D)^3\ne0
\] by the degrees in \(h\) in each family. A finite critical point \(t\) is nonzero since \(D\ne0\). Substituting its value of \(w\) gives a multiple root of the fiber cubic and hence a zero of \(\Delta\). Conversely a zero of \(\Delta\) gives a multiple root and therefore a critical point. The displayed discriminant in \(L\) shows that there are exactly three distinct values. The correspondence is Galois equivariant, so transitivity on the points gives transitivity on the values. Gauss's lemma in \(\bar k[a,h][w]\) now gives absolute irreducibility after taking primitive part. The polynomial changes between \(h\) and \(b\) are invertible.

\textbf{4b. Vertical factors.} The coefficient of \(w^3\) is \(4A\). The coefficient of \(w^2\) is \(B^2\) modulo \(A\). Thus the content divides both \(A\) and \(B^2\). In Family I the coefficient \(-3\) of \(h\) in \(B\) excludes a common nonconstant factor with \(A\). In Family II the only candidate is \(A=3a+E\). At \(a=-E/3\) the value of \(B\) is \(F-gE^2/3\). If it vanishes, every term of \(\Delta\) is divisible by \(A\) and the cubic leading coefficient rules out \(A^2\). Otherwise the content is constant. Write \(\mathcal D\) for the primitive hypersurface in the target. Its valuation in \(\Delta\) is one, so the discriminant is nonsquare. The transitive group on the three roots of the fiber cubic is then \(S_3\), since its only proper transitive subgroup is even.

\par\smallskip\noindent\textbf{Intrinsic direction.} For a hypersurface given by a reduced irreducible polynomial, consider the degree on a generic affine line of fixed direction. We show the \(w\) direction is the only direction giving degree at most three for \(\mathcal D\).

In Family I the full discriminant has weighted degree at most ten with weights \(1,2,3\) for \(a,b,w\). Its \(a^{10}\) and \(a^8b\) coefficients are \[
 -3(4m_0+1)^2(m_0^2+4m_0+6)/16,\qquad
 9(2m_0+5)(4m_0+1)^2/8.
\] Since \(4m_0+1=z^2\ne0\) these coefficients cannot both vanish. In fact \(2m_0+5=0\) gives \(m_0^2+4m_0+6=9/4\). A direction with nonzero \(a\) component gives degree ten if the first coefficient is nonzero. Otherwise write \(a=a_0+\alpha t,b=b_0+\beta t,w=w_0+\gamma t\) with \(\alpha\ne0\). A monomial \(a^i b^j w^l\) contributing \(b_0t^8\) must have \(j\ge1\), \(i+j+l\ge9\) and \(i+2j+3l\le10\). Hence \(j=1,l=0,i=8\). Its contribution is the second displayed coefficient times \(\alpha^8\), nonzero. This works even when a binomial coefficient in a different term vanishes in positive characteristic. At fixed \(a\) and nonzero \(b\) component the degree is five by the term \(81 b^5/8\), with all other terms of lower total degree in \(b,w\).

In Family II the \(a^{10}\) coefficient is \[
 -3(4Tg^3+27)^2/(16T^2),
\] nonzero by the distinct roots of \(X^3+gTX-T\). In directions with fixed \(a\) and nonzero \(b\) component, the leading term is \(-243(3a+E)^2 b^4/(16T^2)\) with all other terms of lower total degree in \(b,w\). Removing content reduces the first degree by at most one and leaves the second unchanged. These computations prove the assertion.

\par\smallskip\noindent\textbf{Extracting the flag.} The previous calculation also singles out the plane of directions with fixed \(a\), by the test of directional degree at most five. Within it, degree five off the \(w\) direction means Family I and degree four means Family II. Here is an algorithm that avoids searching through directions. The highest homogeneous part of the primitive equation is either a pure power of the linear part of \(a\) (degree ten or nine), or \(a_{\rm lin}^8\) times an independent linear form. Indeed the latter case occurs when the Family I coefficient of \(a^{10}\) vanishes. The weight bound leaves only \(a^9,a^8 b\) in total degree nine. For Family II removing a linear content divides the highest part by a multiple of \(a_{\rm lin}\).

Recover the high-multiplicity linear factor up to scalar. In the mixed case the gcd of the top form and its first partials is proportional to \(a_{\rm lin}^7\). In the pure case the power itself suffices. For a pure power of exponent \(n\) prime to the characteristic use the ratios of the mixed coefficients \(X_i^{n-1}X_j\) to a nonzero \(X_i^n\) coefficient, divided by \(n\). For \(p\mid n\) first remove the Frobenius power. After choosing \(a\), treat its value as an indeterminate and take the highest homogeneous part in the two remaining variables. It is proportional to the fourth or fifth power of the restriction of \(b_{\rm lin}\), determining the \(w\) direction. All lines and planes recovered here are defined over \(k\) for inputs in the stated class. Over finite fields inverse Frobenius is available. Over imperfect fields any indicated \(p\)th roots of normalized ratios exist by the input promise.

\section{Inversion of a cubic branch polynomial}\label{inversion-of-a-cubic-branch-polynomial}

\subsection{A descent criterion over a general field}\label{a-descent-criterion-over-a-general-field}

Let \(K\) be any field of characteristic zero or greater than three. Consider the map \[
 w=A t^2+B t+C+D/t,\qquad A D\ne0
 \tag{3}
\] with three distinct finite simple branch values. A double and a simple pole above the rational point at infinity are each invariant under the separable Galois action because the multiplicities are different. Over an imperfect field we must also check inseparability. The pullback divisor has degree three, so each closed residue degree is at most three, whereas any nontrivial inseparable degree would be at least \(p>3\). Both poles are therefore rational. Choose the simple one at zero and the double one at infinity by a fractional linear change. Partial fractions give (3). An isomorphism over the fixed target induces an isomorphism of the smooth projective source curves \cite{Curve}. A projective line automorphism fixing both zero and infinity is \(t\mapsto ct\) for \(c\in K^\times\).

Use the scaling invariants \[
                H=AD^2,\qquad u=\frac{B^3}{A^2D}.
\] In fact substituting \(ct\) replaces \((A,B,D)\) by \((Ac^2,Bc,D/c)\), which leaves both expressions unchanged. This \(H\) is local to Section 5. We define \(M=B^2/A\) only when \(B\ne0\). In that case \(M^2/u=BD\). Thus the normalization in (4) below uses no extraction of roots.

\pdfbookmark[2]{Proposition 5.1}{res6}\hypertarget{hitres6}{}
\begin{statement85}[fixed-target descent]

Write the finite branch polynomial, made monic and translated by its mean \(\eta\), as \(W^3+PW-Q\) with \(W=w-\eta\). Assume it is separable. The following rules enumerate the classes over \(K\) of maps (3) with these branch values.

\begin{itemize}
\tightlist
\item
  If \(PQ\ne0\), the classes correspond to the \(K\)-roots of the quartic in (5) below, obtained by clearing its denominator. If a class with parameter \(u\) is given, the count is one for a noncube \(u\), and \(1+\#\mu_3(K)\) for a cube.
\item
  If \(P=0\), there is one class with \(B=0\). There are as many additional classes as there are roots of \(X^3=4Q/27\) in \(K\).
\item
  If \(Q=0\), for each root \(U\) in \(K\) of \(U^2-540U-5832=0\) take all square roots in \(K\) of \(P/p(U)\), with \(p\) as below. Each choice gives one class. If a class exists, there are four when \(-3\) is a square in \(K\) and two otherwise.
\end{itemize}

In particular every such polynomial gives four classes over an algebraic closure. This calculation includes the two exceptional values of the invariant and requires no transcendence assumption.

\end{statement85}

\noindent\emph{Proof.} First let \(B\ne0\). Set \(M=B^2/A\). The normalization \(s=Bt\) gives \[
 w=s^2/M+s+C+M^2/(us).
 \tag{4}
\] The three coefficients \(u,M,C\) determine the class and are invariant under scaling \(t\). Let \(\eta\) be the mean of the three finite branch values. Write their monic branch equation in the variable \(W=w-\eta\) as \(W^3+P W-Q=0\). Centering \(\Delta\) gives \[
 \eta=C-M/12,\quad P=M^2 p(u),\quad Q=M^3 q_0(u),
\] \[
 p(U)=-\frac{1+216/U}{48},\qquad
 q_0(U)=-\frac{1-540/U-5832/U^2}{864}.
\] First consider branch data with \(PQ\ne0\). The observable invariant is \[
 J_*=\frac{1728\cdot4P^3}{4P^3+27Q^2}
     =\frac{u(u+216)^3}{(u-27)^3}=:\mathcal J(u).
 \tag{5}
\] The separability assumption ensures that the denominator defining \(J_*\) is nonzero. Since \(J_*\) is neither \(0\) nor \(1728\), the quartic has four distinct roots over an algebraic closure. Indeed \[
 {\mathcal J}'(U)=\frac{(U+216)^2(U^2-540U-5832)}{(U-27)^4}.
\] The critical values at these zeros are \(0\) and \(1728\), respectively, by substitution. The pole \(27\) is never a root after clearing denominators. For each solution \(U\) of \(\mathcal J(U)=J_*\) in \(K\) put \[
 M_U=\frac{Qp(U)}{Pq_0(U)},\qquad C_U=\eta+M_U/12 .
 \tag{6}
\] Equality in (5) gives \(P^3q_0(U)^2=Q^2p(U)^3\), so these formulas reproduce both centered coefficients. Every such \(U\) therefore yields a class. No \(B=0\) case can enter, since it has \(P=0\).

Write \(u=27x^3\). The four solutions in a splitting field are \(u\) and \[
 27\left(\frac{\zeta x+2}{\zeta x-1}\right)^3,\qquad \zeta^3=1 .
 \tag{7}
\] To verify completeness of (7), first work with \(x\) indeterminate and adjoin all cube roots of unity. The four expressions solve the monic quartic by substitution. Their distinct poles, including infinity for \(27x^3\), make them distinct rational functions. The resulting factorization identity specializes at any \(x\) with \(x^3\ne1\). Under \(PQ\ne0\) the derivative check above ensures no two roots coincide. Now set \(f(y)=27((y+2)/(y-1))^3\). The map \(f\) from the three roots of \(Y^3-u/27\) to the three alternatives to \(u\) is a bijection defined over \(K\). If \(f(y)\) is fixed by each automorphism of a separable closure, then \(f(\sigma y)=f(y)\) implies \(\sigma y=y\) by injectivity. Since these cubics are separable, \(y\) lies in \(K\). Conversely a rational \(y\) plainly gives a rational alternative. The count therefore holds whether or not \(K\) contains the nontrivial cube roots of unity.

For \(B=0\), dividing \(\Delta\) by \(-4A\) gives \((C-w)^3+27H/4\). Hence \(P=0\), \(Q=27H/4\) and \(\eta=C\). Taking \(s=D/t\) gives the unique class of this kind, \[
                         w=H/s^2+s+C.
 \tag{8}
\] Any alternative with \(B\ne0\) must have \(u=-216\). As \(q_0(-216)=-1/256\), it corresponds to a root of \(M^3=-1728H=(-12)^3H\), with \(C=\eta+M/12\). This exhausts \(P=0\).

Finally suppose \(Q=0\). Then \(P\ne0\), hence \(B\ne0\). Vanishing of \(q_0(U)\) gives the indicated quadratic. Its discriminant is \(314928=16\cdot3^9\), and neither root is \(0,27\) or \(-216\), by substitution. For each root the choice \(M^2=P/p(U)\) and \(C=\eta+M/12\) suffices. There are two distinct choices over the algebraic closure for each \(U\). If one class exists over \(K\), both quadratic roots \(U,U'\) lie in \(K\). The identity \[
             p(U)p(U')=-27/48^2
\] follows from their sum and product. The square class of \(p(U)/p(U')\) is therefore that of \(-3\). This proves the count. \qed

\paragraph{How to use the inverse.}
For a target polynomial in centered form, first solve the following quartic over the coefficient field. Each rational root gives one map in a normalized coordinate. To count maps without writing them down, one may instead count the Galois-stable order-three subgroups below. Finally, Section~\ref{rigidity-for-cubic-addition-maps} imposes the extra constraints from addition of curves. These three questions involve different data.
\paragraph{A single inverse, including both exceptional cases.}
There is an alternative description of \hyperlink{hitres6}{Proposition 5.1} which needs no case distinction. Put \(R=-48P,\ S=-864Q\). For each \(K\)-root of
\[
          27M^4-18RM^2-8SM-R^2=0
\]
set
\[
 V=(R-M^2)/216,\qquad H=(M^3-540MV-S)/5832,\qquad C=\eta+M/12 .
\]
The complete list, up to isomorphism over the fixed target, is
\[
                 w=s+C+V/s+H/s^2.
\]
In particular no division by the candidate \(M\) is necessary.

To see this, use \(s=D/t\) in (3) and define \(M=B^2/A\) also at \(B=0\). Then \(V=BD,\ H=AD^2\) and \(V^2=MH\). The centered formulas above give \(R=M^2+216V\) and \(S=M^3-540MV-5832H\), including at zero. For the converse, the two eliminations can be checked without dividing by \(M\).
\begin{align*}
 46656(MH-V^2)
 &=8M(M^3-540MV-S)-(R-M^2)^2\\
 &=8M^4-20M^2(R-M^2)-8MS-(R-M^2)^2\\
 &=27M^4-18RM^2-8SM-R^2.
\end{align*}
Thus every candidate root satisfies the one relation needed for reconstruction. If \(H=0\) then \(V=0\), so \(R=M^2,\ S=M^3\). This contradicts \(4P^3+27Q^2\ne0\). Each root therefore gives the claimed two poles and the required centered data. The change \(t=1/s\) gives \(A=H,\ B=V,\ D=1\), so the recovered invariant is \(V^2/H=M\). Different roots yield inequivalent maps.

\paragraph{The arithmetic meaning of the four choices.}
On the smooth elliptic curve \(E:y^2=x^3+Px-Q\), let
\[
       \psi_3(x)=3x^4+6Px^2-12Qx-P^2 .
\]
The inverse quartic is \(2304\psi_3(-M/4)\). For a direct verification of the torsion interpretation put \(f(x)=x^3+Px-Q\). Then \(\psi_3=12xf-(f')^2\), so its roots avoid the roots of \(f\), and \(\psi_3'=12f\) proves simplicity. For a point \(T=(x,y)\) above such an \(x\), the tangent formula gives \(x(2T)=f'(x)^2/(4f(x))-2x\). Hence \(\psi_3(x)=0\) exactly when \(x(2T)=x(T)\). Since \(2T=T\) is impossible for an affine point, this means \(2T=-T\). Conversely every nonzero point of order three has \(y\ne0\) and satisfies that identity. The two points with this abscissa generate one subgroup. The abscissa belongs to \(K\) precisely when the subgroup is Galois-stable, even when its two generators are exchanged. The statement thus concerns rational subgroups, without requiring rational generators. This is the usual division-polynomial interpretation. The specific reconstruction here is the relation \(M=-4x\) and the formulas returning the original map.

\paragraph{Counting the rational choices over finite fields.}
Here is a consequence for arbitrary branch data, before imposing the addition-map conditions. Let \(q\) have characteristic greater than three and hold \(\eta\) fixed. Among the \(q^2-q\) separable centered pairs \((P,Q)\) over \(\mathbb F_q\), the numbers with the indicated counts of rational classes are
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
&0 classes&1 class&2 classes&4 classes\\\midrule
\(q\equiv1\pmod3\)&\((q^2-1)/4\)&\(2q(q-1)/3\)&0&\((q-1)(q-3)/12\)\\
\(q\equiv2\pmod3\)&\((q^2-1)/2\)&0&\((q-1)^2/2\)&0\\
\bottomrule
\end{tabular}
\end{center}
We count coefficient pairs, with no quotient by changes of the target coordinate. The inseparable pairs are exactly \((-3z^2,-2z^3)\) for \(z\in\mathbb F_q\), from the unique repeated root. There are \(q\) of them. On the source side use \(V\in\mathbb F_q,\ H\in\mathbb F_q^\times\) with \(C\) determined by \(\eta\). The excluded condition is \(V^3=27H^2\), by the discriminant identity in Section 4 applied with \(A=H,B=V,D=1\). Its solutions are \((3z^2,z^3)\) for \(z\ne0\), with inverse \(z=3H/V\). The total number of rational classes summed over all separable pairs is therefore \((q-1)^2\).

When \(q\equiv2\pmod3\) cubing is bijective and \(-3\) is nonsquare, so each nonempty fiber has size two by \hyperlink{hitres6}{Proposition 5.1}. For \(q\equiv1\pmod3\) each nonempty fiber has size one or four. It has size one precisely when \(H\) is a noncube. Indeed for \(V\ne0\) the parameter \(u=V^3/H^2\) has the same cube class as \(H\). At \(Q=0\) the possible parameters are \((3\pm3\sqrt3)^3\) whenever rational, since a rational root of the quadratic already supplies \(\sqrt3\). At \(P=0\) the nonzero \(V\) case has \(u=-216\), and for \(V=0\) the alternatives are controlled by \(H\) itself. Every noncube \(H\) allows all \(q\) values of \(V\). This gives the singleton column. Subtracting it from the total class count and dividing by four gives the last column. The remaining pairs have no rational class.

\subsection{Rigidity for cubic addition maps}\label{rigidity-for-cubic-addition-maps}

\textbf{5.2a. Comparing in the same field.} The flag in Section 4 gives the line and plane in the common target. Linear parts of two adapted coordinate systems differ by an invertible triangular change. Thus both first pairs generate the same field \(K=k(a,b)\). In common coordinates we have \(w'=\lambda w+\lambda_1 a+\lambda_2 b+\lambda_0\) with \(\lambda\ne0\). This replaces \((A,B,D)\) by \(\lambda(A,B,D)\) and leaves \(u=B^3/(A^2D)\) unchanged. It multiplies \(H=AD^2\) by \(\lambda^3\). A common reduced equation of the surface, divided by its leading coefficient in \(w\), gives identical monic branch data over \(K\).

\textbf{5.2b. Removing the other geometric choices.} At the place \(h=\infty\) a polynomial of \(h\)-degree \(j\) has valuation \(-j\). In Family I the degrees of \(A,B,D\) are \(0,1,2\), giving valuation \(-3+2=-1\) for \(u\). In Family II with \(B\ne0\) the degrees are \(0,0,2\) and the valuation is two. In particular \(u\) cannot be a root of any of the exceptional constant polynomials in Proposition 5.1, since such a nonzero root has valuation zero. Nor can it be a cube, as the valuation of a cube is divisible by three. When \(B=0\) we are in Family II and \(H\) has valuation \(-4\). Thus the extra equation \(M^3=(-12)^3 H\) has no solution in \(K\). All these arguments still apply after extending the constant field. There is exactly one class over \(K\) in every case.

\textbf{5.2c. Identifying the actual branch divisor.} Localize the target at a height-one prime away from \(A=0\). The resulting ring \(R\) is a discrete valuation ring. Divide the cubic by \(A\) to obtain a monic polynomial with discriminant \(\Delta/A^4\). The generated order \(S\) is free of rank three over \(R\). Its integral closure \(\widetilde S\) is finite by normalization over a field and localization \cite{Norm}, hence also free of rank three as it is torsion-free over a discrete valuation ring. The trace matrix for \(S\) is \(T^{\mathsf T} G T\), where \(G\) is the trace matrix for an integral basis of \(\widetilde S\) and \(T\) is the inclusion matrix. The elementary divisor theorem gives \[
 v(\operatorname{disc} S)=v(\operatorname{disc}\widetilde S)
                  +2\,\operatorname{length}_R(\widetilde S/S).
\] At \(\mathcal D\) the left side is one by 4b. Both terms on the right are nonnegative, forcing index length zero and discriminant exponent one. A finite étale algebra has perfect trace pairing, so this place ramifies. Equivalently residue degrees here are at most three by \cite{Val}, hence separable, and index one at all places would give a reduced separable special fiber. At every other height-one prime with \(A\ne0\), 4b gives unit discriminant and the monic order is already étale and normal. The divisor \(A=0\), if present, is linear. Thus \(\mathcal D\) is the unique nonlinear affine branch divisor. An isomorphism over the fixed target preserves its ramified valuations. Together with 5.2a--b this proves Theorem B.

\subsection{Direct recovery from leading coefficients}\label{direct-recovery-from-leading-coefficients}

An alternative to the Hurwitz argument reconstructs the rational cover directly. This also proves the uniqueness needed in \hyperlink{hitres2}{Theorem B} without the Galois calculation of \hyperlink{hitres6}{Proposition 5.1}. The input is a reduced equation promised to come from a type C map. Recognition of arbitrary hypersurfaces is a separate problem.

Extract the flag of Section 4 and choose adapted coordinates. Make the branch polynomial monic in \(w\) and form \(\eta,P,Q\) as in Section 5.1. Work over \(k(a)\) with variable \(b\). Set \[
          R=-48P,\qquad S=-864Q,\qquad R_i=[b^i]R,\quad S_i=[b^i]S.
\] If \(P=0\), the valuation calculation of Section 5.2 rules out the constant \(u=-216\). Return (8) with \(H=4Q/27\) and \(C=\eta\).

\pdfbookmark[2]{Proposition 5.2}{res7}\hypertarget{hitres7}{}
\begin{statement99}[coefficient inverse]

Suppose \(P\ne0\). In Family I set \[
 m_2=\frac{S_6}{R_4},\qquad
 m_1=\frac{2S_5+5m_2R_3}{16m_2^2},\qquad
 M=m_2 b^2+m_1 b+\frac{m_1^2}{4m_2}.
\] In Family II set \[
                       M=-\frac{R_2^2}{8S_4}.
\] In either case recover \[
       C=\eta+M/12,\qquad V=(R-M^2)/216,\qquad
       w=\frac{s^2}{M}+s+C+\frac{V}{s}.
\] The two or four leading coefficients displayed above determine \(M\). The last step uses the full \(R\) and \(\eta\).

\end{statement99}

\noindent\emph{Proof.} In the normalized equation (4) put \(V=M^2/u=BD\). The centered identities give \[
       R=M^2+216V,\qquad
       S=M^3-540MV-5832 V^2/M .
\] Both are polynomials in \(b\) over \(k(a)\) since \(V^2/M=AD^2\). Changes between adapted coordinates replace the old \(a\) by an affine function of \(a\) and the old \(b\) by a degree-one polynomial in \(b\) over \(k(a)\). An affine rescaling of \(w\) with added linear terms rescales \(M,V\) by nonzero constants and changes \(C\) accordingly. The following degree and square properties therefore survive the choice of frame.

In Family I the expression \(B^2/A\) is a nonzero constant in \(k(a)\) times the square of a linear polynomial in \(b\). Write its two highest coefficients as \(m_2,m_1\). Then \(m_2\ne0\), and its constant coefficient is forced by the square property. Also \(V\) has degree three and \(V^2/M\) has degree four. With \(v_3=[b^3]V\), the top two equations in each polynomial are \[
 \begin{aligned}
 R_4&=m_2^2,& R_3&=2m_2m_1+216v_3,\\
 S_6&=m_2^3,& S_5&=3m_2^2m_1-540m_2v_3.
 \end{aligned}
\] Taking the leading ratio and eliminating \(v_3\) gives the asserted expressions. In Family II \(M\) is independent of \(b\) and \(V\) has degree two. Thus \(R_2=216v_2\) and \(S_4=-5832v_2^2/M\) with \(v_2=[b^2]V\ne0\). This gives the second formula. Every numerical denominator is a unit in the stated characteristics. Substitution recovers (4) in both cases. \qed

All polynomial degrees and matrix sizes in the flag and inverse calculations are bounded absolutely. For example the multivariate gcd can be implemented by successive primitive parts and Euclidean divisions in a fixed number of variables. After flag recovery the inverse uses only rational operations. Over \(\mathbb F_q\) the entire procedure takes \(O(\log q)\) field operations, allowing inverse Frobenius in the flag step. The coefficient representation of the input, arithmetic in the given field and exact zero tests are understood.

\subsection{Example}\label{example}

For Family I with \(z=1,E=1,F=G=0\), specialize the adapted first coordinate to \(a=0\). Then \(A=1\), \(B=3b/2\), \(D=-3b^2/4\) and \(C=0\). We obtain \[
 (R_4,R_3,S_6,S_5)=(81/16,-243,729/64,10935/8).
\] The formulas return \(m_2=9/4\) and \(m_1=0\). Subtracting \(M^2\) from \(R\) and dividing by 216 gives \(V=-9b^3/8\). The general reconstruction uses the indeterminate \(a\), so no choice of a nonsingular slice is needed.

\section{The two other branch surfaces}\label{the-two-other-branch-surfaces}

\subsection{Quadratic and diagonal equations}\label{quadratic-and-diagonal-equations}

Use \(H=b-a^2\) and \(Y=w+2a^3-3ab\). For type Q first subtract \((F+G)a\) from the last coordinate of (2). The equation is quadratic in \(t\), with discriminant \[
 \delta_Q=Y^2+\tfrac92 H(H+2F/3)(H+2G/3).
 \tag{9}
\] In particular the cover is obtained by adjoining \(\sqrt{\delta_Q}\) to the target field. For type S use the three \emph{averaged} moments \(a,b,w\) as coordinates, absorbing the affine frame and translation. The centered parameters \(x_i-a\) are the roots of \[
                 X^3-\tfrac32 H X-Y.
 \tag{10}
\] Their ordered triples give the splitting cover. The discriminant is \(-27\delta_S\) with \[
                 \delta_S=Y^2-\tfrac12 H^3.
 \tag{11}
\] Newton's identities, or the six permutations of three independent parameters, give the generic degree six and geometric group \(S_3\). Away from the discriminant a rational ordered triple exists precisely when (10) splits completely.

Both (9) and (11) are absolutely irreducible since the subtracted polynomial in \(H\) has odd degree and \(a,H,Y\) are polynomial coordinates. Each is the only affine branch divisor by the discriminant test. Their total degrees are six, with leading \(a^6\) coefficients \(-1/2\) and \(9/2\). In particular neither equals a type C surface, of degree at least nine. Their common flag is intrinsically recovered from the top power of \(a\) and then the top power of \(b\) on fixing \(a\).

\subsection{Equality in a fixed target}\label{equality-in-a-fixed-target}

\pdfbookmark[2]{Proposition 6.1}{res8}\hypertarget{hitres8}{}
\begin{statement110}

Within Q or within S, equality of surfaces gives isomorphic covers over \(k\). Across Q and S equality is possible exactly in characteristic five with \(F=G=0\) and aligned centered coordinates as below. In this case the sign subfield of the S cover and the Q extension differ by the constant square class of \(-3\).

\end{statement110}

\noindent\emph{Proof.} Comparing two adapted frames gives \[
 a'=u a+v,\quad b'=d b+e a+f,\quad
 w'=g w+i b+j a+l,\qquad udg\ne0.
\] \textbf{6.1a. Comparing the centered forms.} In either case write the equation as \(Y^2-R(H)\). Equality of reduced irreducible hypersurfaces gives proportionality of the polynomials over the algebraic closure, and comparison of the \(w^2\) coefficient fixes the scalar as \(g^2\). Write \(Y'=gY+L(a,b)\). Comparing the coefficient of \(w\) gives \(2gL=0\), hence \(L=0\). Comparing \(a^3\) and \(ab\) in this identity gives \(2u^3=2g\) and \(3ud=3g\), respectively. Thus \(g=u^3\), \(d=u^2\), and \(H'=u^2H+(e-2uv)a+f-v^2\).

\textbf{6.1b. Comparing the residual cubics.} Put \(h_0=(e-2uv)a+f-v^2\) and write the second residual polynomial as \(\alpha'X^3+\beta'X^2+\cdots\). In \(R'(u^2H+h_0)=u^6R(H)\) the prime labels the second polynomial. The coefficient of \(H^3\) says both leading coefficients agree. That of \(H^2\) on the left is \(u^4(3\alpha'h_0+\beta')\), so \(h_0\) is constant and \(e=2uv\). Across types the leading coefficients agree precisely when \(-9/2=1/2\), or \(p=5\). The S polynomial has one triple root. The Q roots \(0,-2F/3,-2G/3\) must then coincide, giving \(F=G=0\). Both triple roots are zero, so \(h_0=0\). Conversely these identities with \(Y'=u^3Y\) suffice, for instance in the common frame with \(F=G=0\).

For two Q equations proportionality by \(g^2\) identifies the quadratic extensions. For two S equations the triple root in \(H\) forces \(H'=u^2 H\), and scaling the roots of (10) by \(u\) identifies the splitting fields. For a Q and S coincidence the factor \(-27\) gives the asserted square class. \qed

In \(\mathbb F_{5^n}\) the element \(-3\) is square exactly when \(n\) is even. In the even case a Q omission means the Frobenius of (10) is odd, which already implies an S omission. In the odd case a Q omission requires even Frobenius, and simultaneous omission requires a three-cycle. These are the last two lines of the table in \hyperlink{hitres3}{Theorem C}. This phenomenon involves different affine frames. In the unscaled signed-moment setup one must first convert equal-sign sums to averages before comparing equations.

\subsection{The collision counted exactly}\label{the-collision-counted-exactly}

\pdfbookmark[2]{Corollary 6.2}{res9}\hypertarget{hitres9}{}
\begin{statement116}

Suppose one Q and one S map have the same surface and \(q=5^n\). The number of targets in neither image, including all exceptional fibers, is \[
 \begin{cases}
 q\big((q^2-1)/3+q-1\big),&n\text{ odd},\\
 q\big(q(q-1)/2+2(q-1)/3\big),&n\text{ even}.
 \end{cases}
\]

\end{statement116}

\noindent\emph{Proof.} Proposition 6.1 reduces both maps to the same centered variables, since scaling the roots of (10) preserves splitting. The variable \(a\) contributes a factor \(q\). When \(H\ne0\), (2) with \(F=G=0\) gives a rational representation precisely when \(\delta_Q\) is a square, including zero. For odd \(n\) a simultaneous omission there is exactly an irreducible polynomial (10). The number of monic irreducible depressed cubics is \((q^2-1)/3\), by taking Frobenius orbits of length three among the trace-zero elements of \(\mathbb F_{q^3}\). The only trace-zero base element is zero. None of these cubics has \(H=0\), since cubing permutes \(\mathbb F_q\) for odd \(n\).

For even \(n\) and \(H\ne0\) it suffices to count nonsquare values of \(Y^2-H^3/2\). The sum of its quadratic character over \(Y\) is \(-1\) for each such \(H\), by counting pairs with \((Y-Z)(Y+Z)=H^3/2\). In total there are \(q-1\) zero values over these \(H\), since exactly half give nonzero squares \(H^3/2\). This leaves \(q(q-1)/2\) nonsquares.

Finally \(H=0\) gives \((x-a)(y-a)=0\) in Q, so Q represents exactly \(Y=0\) on this slice. Type S requires \(X^3-Y\) to split. This excludes every nonzero \(Y\) for odd \(n\), and two thirds of them for even \(n\). \qed

\paragraph{A small-field check.}
Over $\mathbb F_5$ take the two maps of \hyperlink{hitres9}{Corollary 6.2} in the coordinates of the moment curve $\gamma$. They send $(x,y,z)$ to $\gamma(x)+\gamma(y)-\gamma(z)$ and $2(\gamma(x)+\gamma(y)+\gamma(z))$ respectively, since $3^{-1}=2$. A direct enumeration of the two images leaves 60 of 125 vectors uncovered. Here one can count the exceptional fibers directly. Discarding them before applying a generic density would change the finite question.

\section{An explicit simultaneous omission estimate}\label{an-explicit-simultaneous-omission-estimate}

We prove \hyperlink{hitres3}{Theorem C}. A uniform estimate matters because a constant depending arbitrarily on \(m\) gives no logarithmic covering obstruction. All maps here are over \(\mathbb F_q\). Keep a single representative of each surface, using S for a joint Q and S group. Use \(C_2\) for Q alone and \(S_3\) for each remaining group. A type C representation requires at least one fixed point on three letters. Type S requires the identity.

\subsection{Exceptional targets and transverse lines}\label{exceptional-targets-and-transverse-lines}

For each C map exclude zeros of \(hAD\Delta\), and include a factor \(B\) if \(B\) is not identically zero. Its resulting polynomial has total degree at most \(2+1+4+10+2=19\). For Q exclude zeros of \(h(F-3h)(G-3h)\delta_Q\) and for S those of \(\delta_S\). Each degree is at most 20. Denote the product over the original list by \(E_*\), of degree at most \(20m\). Outside it the root and splitting descriptions hold by the rational parametrizations and their inverses. Equal-surface C maps give the same root counts since normalization uses \(s=Bt\) or \(s=D/t\) with the coefficients nonvanishing where required. In the first case \(M\) and \(u\) computed in common coordinates are equal as rational functions and regular there. Equal Q or equal S groups behave as in \hyperlink{hitres8}{Proposition 6.1}.

Choose \(U,V\) independently uniformly in \(\mathbb F_q^3\) and put \(L(t)=U+tV\). We allow zero direction and discard it among bad lines. Form the squarefree product \(Z\) of the distinct nonlinear branch polynomials and the distinct nonconstant linear contents of the C discriminants, once each up to scalar. Its degree \(d\) satisfies \(d\le10m\), since a linear content is included in the degree of its full discriminant. With probability of failure at most \[
                     (2d^2+20m)/q,
 \tag{12}
\] \(Z(L(t))\) has degree \(d\) and is squarefree over the algebraic closure, and \(E_*(U)\ne0\).

Indeed the degree condition is the nonvanishing of the top form at \(V\). The discriminant of a degree-\(d\) polynomial is homogeneous of coefficient degree \(2d-2\). Its substitution has degree at most \(d(2d-2)\) in \(U,V\). A general line is transverse. To see nonvanishing directly, over the algebraic closure the singular set of the reduced surface has dimension at most one. Lines with a marked intersection there have parameter dimension at most \(1+3+1=5\) in the six-dimensional space of pairs \((U,V)\). Lines tangent at smooth points give at most \(2+2+1=5\), using a direction in the tangent plane and the marked parameter. This proves the claim by the polynomial zero bound. The case \(V=0\) fails the degree condition.

On such a line the square classes of the chosen discriminants are geometrically independent in \(\overline{\mathbb F}_q(t)\), since each has a simple zero from its own nonlinear factor shared by no other chosen discriminant. For C, the linear content can be shared but does not affect this argument. Thus each cubic group contains an odd permutation. The only remaining possibility besides \(S_3\) is a group generated by one transposition.

\subsection{A variance argument for transitivity}\label{a-variance-argument-for-transitivity}

\pdfbookmark[2]{Lemma 7.1}{res10}\hypertarget{hitres10}{}
\begin{statement128}

For each retained cubic polynomial of type C or S, the probability that a line passes the conditions in Section 7.1 but has geometric group generated by one transposition is at most \(36/q\) for \(q\ge625\).

\end{statement128}

\noindent\emph{Proof.} On the target define \(N\) as the number of distinct rational roots of this cubic off its own exceptional polynomial, and zero on that polynomial. Then \(0\le N\le3\) and \(\mathbb E N\le1\). For type C this follows by counting the \(q^3\) ordered input triples, since every root off the exceptional locus corresponds to one such triple. For S, for each \(a,b,X\) there is precisely one \(w\) solving (10). This again gives at most \(q^3\) incidences.

The points \(U+tV\) and \(U+t'V\) are independent and uniform for \(t\ne t'\). Thus \[
 \operatorname{Var}\left(q^{-1}\sum_t N(U+tV)\right)\le9/q.
\] \textbf{7.1a. The mean on a reducible line.} Suppose the geometric group is generated by a transposition. It fixes a unique letter. The arithmetic group normalizes the geometric group and so must preserve this singleton. The corresponding root lies in \(\mathbb F_q(t)\). On the good open the equation is monic after division by its invertible leading coefficient. The rational root is integral there and extends through every good parameter because the coordinate ring of the open line is integrally closed. The discriminant is invertible there, so the other two roots remain distinct. Frobenius either fixes both or interchanges them according to the square class of the discriminant. This gives \(N=2+\chi(\Delta_L(t))\) on that open, where the discriminant is the actual one including its constant.

\textbf{7.1b. The variance bound.} The line test retained the whole primitive factor and any linear content. Thus \(\Delta_L\) is squarefree up to a scalar, nonconstant and of degree at most ten. The quadratic character bound \cite[Theorem 5.41]{LN} gives absolute sum at most \(9\sqrt q\). The exceptional polynomial for this map is nonzero at \(U\) and loses at most 20 parameters, each costing at most three. For \(q\ge625\) the line average is therefore at least
\[
 2-\frac{9}{\sqrt q}-\frac{60}{q}
 \ \ge\ 2-\frac9{25}-\frac{60}{625}=\frac{193}{125}>\frac32.
\] Its unconditional mean is at most one, since the transformation \((U,V)\mapsto(U+tV,U+t'V)\) is invertible for distinct parameters. Each summand has variance at most nine and distinct summands have zero covariance. Chebyshev at deviation \(1/2\) now gives \((9/q)/(1/2)^2=36/q\). \qed

The discarded probability is at most \((2(10m)^2+20m+36m)/q\le256m^2/q\). On a remaining line each cubic group is transitive and contains an odd permutation. The transitive subgroups of \(S_3\) have orders three and six, so the group is \(S_3\).

\par\smallskip\noindent\textbf{From individual groups to the product.} Add one geometric splitting field to the previous compositum. Their intersection is Galois. A nontrivial quotient of \(C_2\) or \(S_3\) has a quotient of order two. Thus a nontrivial intersection would contain the new field's unique quadratic subfield. By induction the previous group is a direct product. A homomorphism from it to \(C_2\) is a product of homomorphisms from its factors, each trivial or the sign. The quadratic field in question would therefore be generated by the square root of a product of previous discriminants. At a simple zero of the new nonlinear factor the new discriminant has odd valuation and every previous one has valuation zero. This contradicts equality of square classes. Trivial intersection of these finite Galois extensions implies linear disjointness. Induction proves the geometric product, and the arithmetic group is equal to it since it lies in the same product.

\subsection{The cost of a class function}\label{the-cost-of-a-class-function}

On a good line delete the zeros of \(E_*\) and infinity. Let \(s\le20m+1\) count the deleted geometric points. Write \(G\) for the product above. For a real class function \(f\) on \(G\), define \[
 f=\sum_\rho c_\rho\chi_\rho,\qquad
 \|f\|_{\rm ch}=\sum_\rho |c_\rho|\dim\rho.
\] The norm multiplies for exterior tensor products of class functions on different factors. If \(f\) takes values in \([0,1]\), the difference between its average over \(G\) and its sum over rational good parameters divided by \(q\) is bounded by \[
 \frac{(s-2)\|f\|_{\rm ch}}{\sqrt q}+\frac{s-1}{q}.
 \tag{13}
\]

Here are details of the character estimate. It suffices to show that for each nontrivial irreducible character the sum over the open line has absolute value at most \((s-2)(\dim\rho)\sqrt q\). We give the multiplicity calculation for these particular groups. Let \(Y\) be the connected finite étale Galois cover of the open line given by the joint splitting field, with all deck transformations defined over \(\mathbb F_q\). The equality of arithmetic and geometric groups ensures geometric connectedness. Write \(H_c^i\) for compactly supported étale cohomology over the algebraic closure with characteristic-zero \(\ell\)-adic coefficients, \(\ell\ne p\). Use a complex embedding for eigenvalue bounds. We use the curve trace formula, finite-group invariants for a quotient and the Weil bound for smooth projective curves \cite{W,St}.

\textbf{7.3a. The dimension formula.} For a subgroup \(J\le G\), the quotient \(Y/J\) is a connected étale cover of the open line of degree \(n=[G:J]\). Complete it to a smooth projective curve of genus \(g_J\). Write \(r_J\) for the number of geometric points above the \(s\) punctures. All inertia orders divide the order of the Galois group, a product of powers of two and three. Thus \(p>3\) makes ramification tame. At each puncture the sum of ramification indices is \(n\) over the algebraic closure. Summing the indices minus one over all missing fibers gives \(ns-r_J\). Riemann--Hurwitz \cite{RH} gives \[
        2g_J-2=-2n+ns-r_J,\qquad
        2g_J+r_J-1=1+n(s-2).
\] The compact-support localization sequence adds \(r_J-1\) dimensions from the punctures to the \(2g_J\) dimensions of first cohomology of the completion. To pass from the quotient to invariants, push the constant sheaf forward along the finite étale map \(Y\to Y/J\). The fibers are finite sets, so higher direct images vanish and the invariant subsheaf is the constant sheaf. Averaging over \(J\) is a projector in characteristic zero and commutes with cohomology. Thus \[
       \dim H_c^1(Y)^J=1+n(s-2).
\] \textbf{7.3b. Traces on quotients.} A geometric fiber on the quotient is a copy of \(G/J\) with Frobenius acting by the corresponding class, up to inverse convention, which does not affect fixed-point counts. The sum of its permutation character is the rational point count of \(Y/J\). Since this open curve is geometrically connected and nonproper, compactly supported degree zero vanishes and degree two contributes \(q\) by the trace formula \cite{St}. Hence the sum is \(q\) minus the Frobenius trace on \(H_c^1(Y)^J\).

\textbf{7.3c. Extracting one irreducible.} A sign character is the permutation character on two points minus the trivial character. The standard character of \(S_3\) is the three-point character minus the trivial character. Multiplying over distinct factors expresses every irreducible as \(\chi_\rho=\sum_J a_J\mathbf1_{G/J}\), where \(\mathbf1_{G/J}\) denotes the permutation character. For nontrivial \(\rho\), taking the inner product with the trivial character gives \(\sum_Ja_J=0\) by transitivity, while evaluation at the identity gives \(\sum_J a_J[G:J]=\dim\rho\).

Write \(H_c^1(Y)=\bigoplus_\lambda V_\lambda\otimes M_\lambda\) over a splitting coefficient field. The deck transformations are rational and commute with Frobenius, so Frobenius acts on the multiplicity spaces. Frobenius reciprocity gives \(\sum_J a_J\dim V_\lambda^J=\mathbf1_{\lambda=\rho}\). The weighted sum of the traces from 7.3b therefore cancels the \(q\) terms and leaves the negative trace on \(M_\rho\). The dimension formula of 7.3a gives \[
             \dim M_\rho=\sum_Ja_J(1+[G:J](s-2))=(s-2)\dim\rho .
\]

\textbf{7.3d. The error.} Eigenvalues on the quotient of the permutation space of the punctures have complex absolute value one. Those on the first cohomology of the smooth completion have absolute value \(\sqrt q\) by Weil \cite{W}. The localization sequence is Frobenius equivariant, so the same upper bound holds on \(M_\rho\). This proves the nontrivial-character estimate. The trivial character contributes the missing affine parameters, at most \(s-1\) since infinity was deleted, with coefficient at most one. Dividing by \(q\) gives (13).

\subsection{Proof of the mixed law}\label{proof-of-the-mixed-law}

Write \(\epsilon\) for sign and \(\tau\) for the two-dimensional standard character. The Q omission indicator is \((1-\epsilon)/2\). For C the omission class consists of the three-cycles with indicator \((1+\epsilon-\tau)/3\). For S the indicator is \(1-(1+\epsilon+2\tau)/6\). Their trivial coefficients and character norms are the first three rows of the table. Section 6 gives the other two indicators, namely the transposition indicator and the three-cycle indicator in that order.

The simultaneous indicator is the exterior product over groups. On good lines apply (13) with norm \(\nu_*\). At the deleted parameters the difference between the actual indicator and the constant mean is at most one. More precisely one applies the nontrivial character estimate on the open line and adds the deviation at deleted parameters only once. Bad lines cost at most their probability. The average over all parametrized lines equals the original target average because each \(U+tV\) is uniform. We obtain (1) since \(256m^2+20m\le500m^2\). For \(q<625\) we use \(m\ge1\) and \(\nu_*\ge1\) from the table. The right side of (1) exceeds \(20/25+500/625=8/5\), whereas the left side is at most one. This proves \hyperlink{hitres3}{Theorem C}. \qed

The same argument applies to any \([0,1]\)-valued function of the retained Frobenius classes on the open set, with its group mean and character norm replacing \(\mu_*\) and \(\nu_*\). In particular it gives joint statistics for counts of representations, provided the count is first converted into a bounded test. For clarity, when \(q<625\) put \(M=\max f\). On the exceptional set we may give the original statistic any value in \([0,1]\). Off that set the deviation from the group mean is at most \(M\le\min(1,\|f\|_{\rm ch})\) by the character expansion. The exceptional fraction is at most \(20m/q\). For \(u=\|f\|_{\rm ch}\), the desired estimate follows from
\[
 \min(1,u)\le \tfrac45 u+\tfrac15
 \le \frac{20m u}{\sqrt q}+\frac{500m^2-20m}{q}.
\]
This also covers the zero test.

\section{Consequences}\label{consequences}

\subsection{Covering and the cost of input curves}\label{covering-and-the-cost-of-input-curves}

Dividing (1) by the main term bounds the relative error by \[
            20m\,4^r q^{-1/2}+500m^2\,3^r q^{-1}.
 \tag{14}
\] In fact the factor \(4^r\) may be replaced by \(2^{r_2}4^{r_4}\) where \(r_i\) counts rows used with \(\nu/\mu=i\). Each allowed map costs at most a factor four. For any fixed \(\varepsilon>0\), if \(m\le(1/4-\varepsilon)\log_2 q\) then both errors tend to zero. An explicit sufficient condition for an omission is that (14) be less than one. For instance \(m\le\frac14\log_2 q-\log_2\log_2 q\) suffices for all large \(q\). For Q and S only and \(p\ne5\) the same calculation gives \(m\ge(1/2-o(1))\log_2 q\) for a covering.

A fixed type C sum misses a fraction \(\theta_q=1/3+O(q^{-1/2})\). A union of \(k\) independent uniform translates has expected omitted size \(q^3\theta_q^k\). Taking \(k=\lceil3\log_3 q\rceil+1\) makes this less than one for large \(q\). Thus for the least number of allowed maps \(M(q)\) we have \[
 (1/4-o(1))\log_2 q\ \le\ M(q)\ \le\ \lceil3\log_3 q\rceil+1 .
\] The same bounds hold with only C allowed. The optimal leading constants remain undetermined.

For the curve count let \(t\) denote the number of available affine curves. At most \(\binom{t+2}{3}\) different unordered choices with repetitions can be made. Thus \(t\ge(3\log_2 q/2)^{1/3}(1-o(1))\) when the allowed choices cover. For an upper bound, use three separate lists of translates of the three summands of one type C map. Set \(n=\lceil(4\log_3 q)^{1/3}\rceil\). Choose \(n\) distinct offsets along each of the \(b\) and \(w\) axes of the Family I example of Section 5.4. The \(n^2\) pairwise sums are distinct. Moreover the corresponding translated branch surfaces are distinct. Indeed a translation stabilizing a type C surface must preserve its intrinsic equation. To see this, use the following property of the chosen example.

At fixed \(a\) its branch polynomial is monic after normalization in \(w\), with mean \(C-B^2/12\). This mean has a nonzero quadratic coefficient in \(b\) since \(B=2a-3h\). A translation of \(b\) by a nonzero amount changes its linear coefficient in characteristic greater than three. A pure translation in \(w\) changes the mean itself. Thus the \(n^2\) surfaces are distinct. By (14) the first two lists, with one fixed third curve, leave a fraction \((1+o(1))3^{-n^2}\) uncovered. Now choose \(n\) independent uniform offsets for the third curve. The expected number remaining is \[
 q^3 \big((1+o(1))3^{-n^2}\big)^n=o(1)
\] since \(n^3\ge4\log_3 q\) and the accumulated logarithmic error is \(o(n)\). This uses \(3n\) curves and only allowed cubic sums. The offset strategy follows \cite[Section 2]{D}.

\subsection{Energy and a necessary role for higher degrees}\label{energy-and-a-necessary-role-for-higher-degrees}

For a union \(A\) of affine twisted cubics write \(R_A(y)\) for the number of ordered triples of points of \(A\) with sum \(y\), and \(E_3(A)=\sum_y R_A(y)^2\). Let \(U\) be the union of the images of \textbf{all} allowed triples from these curves, with repetitions permitted. A triple of translates of a common curve is included in S. Write \(L_q=\log_2 q\).

\pdfbookmark[2]{Theorem 8.1}{res11}\hypertarget{hitres11}{}
\begin{statement153}

Among unions satisfying \(U=\mathbb F_q^3\), the least energy has order \(q^3 L_q^2\). More explicitly every such union satisfies \[
                E_3(A)\ge (9/4-o(1))q^3 L_q^2 .
\] For each fixed \(K>0\), put \(t_K=\lfloor K^{1/6}\rfloor\) and \(m_K=\binom{t_K+2}{3}\). Uniformly for unions with \(E_3(A)\le Kq^3\) one has \[
            |\mathbb F_q^3\setminus U|/q^3
              \ge 3^{-m_K}-O_K(q^{-1/2}).
 \tag{15}
\] In particular if \(3A=\mathbb F_q^3\) under this energy constraint, every representation of each of these targets must use a triple outside Q, C and S. Its degree is at least four.

\end{statement153}

\noindent\emph{Proof.} Discard identical curves. Two distinct curves meet in at most nine points by Bézout. For example, a general plane projection over the algebraic closure is injective on their finite intersection and sends the two curves to different plane curves of degrees at most three. To see distinctness, project from a center outside the cone over the second curve with vertex a fixed point of the first off the second. The projective closures determine the affine curves. Thus any \(j\) available curves give \(|A|\ge jq-9\binom j2\). Every curve has exactly \(q\) affine rational points, since its parameter is recovered by an affine linear function.

Cauchy--Schwarz gives \(E_3(A)\ge |A|^6/q^3\). For a covering by allowed triples, Section 8.1 lets us take \(j=(1-o(1))(3 L_q/2)^{1/3}\), giving the displayed lower bound. Conversely the construction with \(3n\) curves in Section 8.1 has \(E_3(A)\le6(3n)^6q^3\). Indeed partition \(A\) into disjoint subsets of the curves. With the unnormalized Fourier transform on the additive group, \(E_3(A)=q^{-3}\sum_\chi|\widehat{1_A}(\chi)|^6\). The triangle inequality in \(\ell^6\) and the single-curve bound give the claim.

If \(E_3(A)\le Kq^3\), then \(|A|\le K^{1/6}q\). Taking \(j=t_K+1\) would violate the intersection bound once \(q\) is sufficiently large in terms of \(K\). Thus there are at most \(t_K\) distinct curves. Use (1) on at most \(m_K\) allowed choices, each group contributing at least \(1/3\). If the list is empty the result is immediate. \qed

Estimate (15) concerns a specific finite-field model. It leaves open whether the remaining degrees can cover the required positive fraction. In the signed-translate family of \cite{D} all triples are allowed, whereas arbitrary affine frames admit further triples.

\subsection{Symmetric difference of two rational images}\label{symmetric-difference-of-two-rational-images}

Let \(d_q=q^{-3}|\mathcal S_1\mathbin{\triangle}\mathcal S_2|\) for two type C maps. Equivalent maps satisfy \(d_q\le40/q\) by the exceptional polynomial bound. Otherwise, the two omission indicators \(f_1,f_2\) have group mean \(1/3\) and the disagreement indicator \(f_1+f_2-2f_1f_2\) has mean \(4/9\). Its character norm is at most \(2(4/3)+2(4/3)^2=56/9\). Consequently \[
 \left|d_q-\tfrac49\right|\le 250/\sqrt q+2000/q .
 \tag{16}
\] The statistic concerns rational images in a fixed target. If both defining maps are known, one can instead compare the two primitive branch equations exactly, up to a scalar, by Theorem B. The estimate for image disagreement is useful when only the two images are specified. We claim no computational advantage over symbolic comparison.

\subsection{A converse from approximate agreement}\label{a-converse-from-approximate-agreement}

For any sequence of pairs of type C maps with \(q\to\infty\), if the limsup of the disagreement fractions is strictly below \(4/9\), then all sufficiently late pairs are equivalent. The constant is sharp by two distinct fixed translates of the example in Section 8.1. The proof follows directly from (16) and \hyperlink{hitres2}{Theorem B}. Thus image agreement on a sufficiently large fraction of the target determines the generic extension, even when the branch equation has not been supplied.

\section{Checks and limits}\label{checks-and-limits}

The script \texttt{inverse\_audit.py} compares the centered coefficient map with the quartic inverse on every separable pair over the 24 prime fields from 5 through 101. The other scripts address separate parts of the argument. The generic quotient calculation works over \(\mathbb Q(a,b,w)\) and reproduces all 18 lengths in Section 3, with independent target coordinates. The modular script compares 108 specializations and tests the conic conditions for normalized \(c,d,e\) over five prime fields. It includes nonsplit conics by the conjugacy of their ends. The reconstruction checks use exact arithmetic and the counting examples enumerate the input triples. For \hyperlink{hitres6}{Proposition 5.1} a separate program enumerates the normalized maps and compares their class counts with the inverse formulas for every separable centered polynomial over the twelve prime fields from 5 through 43. For \hyperlink{hitres7}{Proposition 5.2} it compares the output with independently normalized input formulas after hiding the target frame. A second implementation recovers the scale using power series. These computations do not certify the general arguments.

The file \texttt{fiber\_strata.py} computes the boundary series of \hyperlink{strata14}{Proposition 3.1} and independently measures affine lengths by counting standard monomials. It checks all 125 targets over \(\mathbb F_5\) and eight targets in each of seven further prime fields. The four lengths over \(\mathbb F_5\), in descending order, occur \(100,20,4,1\) times. The accompanying \texttt{finite.py} tests four specializations per witness in six characteristics. It also counts roots of the inverse quartic over all separable centered pairs in four quadratic extensions. The resulting counts agree with the first row of the formula in Section 5.1.
\[
\begin{array}{r@{\quad}rrrr}
\toprule
 q&0\text{ classes}&1\text{ class}&2\text{ classes}&4\text{ classes}\\
\midrule
25&156&400&0&44\\
49&600&1568&0&184\\
121&3660&9680&0&1180\\
169&7140&18928&0&2324\\
\bottomrule
\end{array}
\]
For a numerical illustration take Family I with \(z=1,E=1,F=G=0\) and Family II with \(v=(1,2,-3)\) and \(E=F=G=J=0\). Add the translate of the first by one in the \(w\) direction. The two families are distinguished by the degree in the flag plane, and the translate changes the mean. The table gives fractions omitted, rounded to six places.

\begingroup\normalfont\small\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(q\) & I & II & I and II & All three \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
31 & 0.348595 & 0.349434 & 0.118559 & 0.038602 \\
61 & 0.341306 & 0.341526 & 0.114741 & 0.038074 \\
101 & 0.338202 & 0.338348 & 0.113649 & 0.037754 \\
151 & 0.336608 & 0.336644 & 0.112796 & 0.037522 \\
211 & 0.335684 & 0.335703 & 0.112577 & 0.037548 \\
Limit & \(1/3\) & \(1/3\) & \(1/9\) & \(1/27\) \\
\end{longtable}\endgroup

For \hyperlink{hitres9}{Corollary 6.2} we enumerated \(x+y-z\) on the moment curve and the average of three moment-curve points, coordinate by coordinate. The fields of orders 25 and 125 were represented modulo \(T^2-2\) and \(T^3+T+1\) over \(\mathbb F_5\). Observed joint omissions agreed with the exact predictions of 60, 7,900 and 666,500 for \(q=5,25,125\). Both reconstruction procedures recover the normalized coefficients in five rational examples after an affine change mixing the target coordinates. These include the two cases of Family II content and a separate \(B=0\) test over a rational branch equation whose summands split after extending constants.

The restriction to the three classes in \hyperlink{hitres3}{Theorem C} matters. At the level of equations a depressed quartic may have a given cubic resolvent. For instance \[
 T^3+BT^2+(C-w)T-h^2
\] is the squared-pair-sum resolvent of \[
 s^4+(B/2)s^2+hs+(w-C+B^2/4)/4 .
\] To check it factor the quartic as \((s^2+ls+r)(s^2-ls+v)\) and substitute \(T=l^2\). A three-cycle on the pair partitions fixes a root of the quartic. Thus on separable fibers such a companion can cover the cubic omissions. This calculation supplies no additive realization. The intersection questions for other degrees, especially degree four, are outside Theorem C.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.

\end{document}